\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,pict2e,mathrsfs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The smallest root and Poisson spacings of polynomial congruences},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}

\newcommand{\cR}{\mathcal R}
\newcommand{\ov}{\overline}
\newcommand{\wt}{\widetilde}
\newcommand{\e}{\mathrm e}

\DeclareMathOperator{\Nm}{N}
\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}

\newcommand{\cG}{\mathcal G}
\newcommand{\cO}{\mathcal O}
\newcommand{\cL}{\mathcal L}

\newcommand{\bh}{\boldsymbol h}
\newcommand{\bu}{\boldsymbol u}

\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\bY}{\boldsymbol Y}

\newcommand{\by}{\boldsymbol y}
\newcommand{\bm}{\boldsymbol m}
\newcommand{\bp}{\boldsymbol p}

\DeclareMathOperator{\Gal}{Gal}
\begin{document}
\begin{center}
{\LARGE\bfseries The smallest root and Poisson spacings\\[3pt]
of polynomial congruences\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $F$ be an integral polynomial of degree at least two with
no multiple root and no nonnegative integer root.
Choose $q$ uniformly among the moduli in $(X,2X]$ for which
$F$ has a root. If there are $R$ roots and the least one is
$r$, we prove that $Rr/q$ converges in law to an exponential
variable of mean one. This gives the normal order conjectured
by Cri\c{s}an and Pollack. For irreducible $F$ the least
root and the smallest cyclic gap are asymptotically independent
on their respective scales. The second scale is set by the
number of distinct differences. After deleting fixed integer
values we couple both rescaled sets to independent Poisson
processes in logarithmic windows to the right of zero.
The largest cyclic gap in integer units has order
$q(\log R)/R$ with probability tending to one.
The results allow fixed real powers of $R$ as weights.

We approximate the local contributions in the Chinese
remainder theorem by Haar measure on a translated torus
preserving their rational relations. We combine Hu's repeated
differencing with a bound for short sums of reciprocals
in progressions. To estimate void probabilities we stop an
inclusion-exclusion expansion before a dependence can occur.
\end{abstract}

\begingroup\small
\tableofcontents
\endgroup

\par\Needspace{9\baselineskip}
\section{How far is the first root from zero?}\label{sec:results}

If the congruence $x^2+1\equiv0\bmod q$ has $R$ roots,
the average gap between them, including the gap across zero,
is $q/R$. How well does this predict the distance from zero
to the first root? Ordering the roots introduces a difficulty.
For example, the four roots modulo $65$ are
\[
           8,\quad 18,\quad 47,\quad 57.
\]
The two sides of zero are exact reflections of each other.
Even among the gaps away from zero there is a repetition,
since $18-8=57-47$. We will see that one can use a Poisson
law on the positive side of zero. For the \emph{smallest}
gap anywhere on the circle, the repetitions change even
the exponent in the normalization.

Fix $F\in\Z[T]$ of degree $d\ge2$ with no multiple root.
Write $\Xi$ for its set of roots in a splitting field $K$,
and put
\[
   \cR_q=\{x\in\Z/q\Z:F(x)=0\},\qquad \rho(q)=|\cR_q|.
\]
We use representatives in $[0,q)$ and call $q$ admissible
when $\rho(q)>0$. For fixed $\sigma\in\R$ choose $q$ from
$X<q\le 2X$ with probability proportional to
\begin{equation}\label{eq:weight}
 w(q)=
 \begin{cases}
     \rho(q)^\sigma & \text{if }q\text{ is admissible},\\
     0 & \text{otherwise}.
 \end{cases}
\end{equation}
All limits are as $X\to\infty$. We abbreviate $R=\rho(q)$.
Irreducibility is over $\Q$. The choices $\sigma=0,1$ give equal weight to admissible
moduli and equal weight to individual roots, respectively.

\begin{thm}\label{th:first}
Suppose $F$ has no nonnegative integer root and let
$r(q)=\min\cR_q$. For every fixed $v\ge0$,
\begin{equation}\label{eq:first}
                  \Pr\big(Rr(q)>vq\big)\longrightarrow e^{-v}.
\end{equation}
\end{thm}

Let $\delta_j$ be the proportion of elements of $\Gal(K/\Q)$
fixing exactly $j$ roots in $\Xi$. Define
\begin{equation}\label{eq:kappa}
  \kappa_\sigma=\sum_{j=1}^d\delta_j j^\sigma\log j.
\end{equation}
In particular $\kappa_\sigma>0$ by the contribution of the identity.

\begin{cor}\label{cor:normal}
Under the hypotheses of Theorem~\ref{th:first},
\[
         r(q)=q/(\log q)^{\kappa_\sigma+o_{\Pr}(1)}.
\]
For $\sigma=0$ the exponent tends to $\kappa_0$ on a set
of relative density one among the admissible moduli.
For an irreducible quadratic $\kappa_0=(\log 2)/2$.
\end{cor}

This is the normal order predicted by Cri\c{s}an and Pollack
\cite[after Proposition~1.3]{CP}. Their Theorem~1.2 and
Proposition~1.3 give upper and lower bounds by powers of
$\log q$ for $q/r(q)$. The proof of their upper bound on
$r(q)$ gives $r(q)<q/(\log q)^u$ for almost all
admissible $q$ whenever $u<\kappa_0/2$.
For $(T+1)(T+3)$ the exponent $\log 2$ was obtained in
\cite[Corollary~2.3]{Split} by a second moment for dilated
roots and a sieve for small representatives.
In Corollary~\ref{cor:normal} and throughout this paper
$F$ may be reducible. The condition on integer roots in
Theorem~\ref{th:first} is necessary. A fixed nonnegative
integer root gives $Rr(q)/q\to0$.

\subsect{Two scales in the same modulus}
Write
\[
       \cD_q=\cR_q-\cR_q\quad\text{in }\Z/q\Z,\qquad
       D_q=|\cD_q|.
\]
We always count distinct residues. List the normalized roots
$x/q$ in order on $\T=\R/\Z$, and let $G_i$ be the forward
gap at point $i$, with cyclic indices. Put
$G_{\min}=\min_i G_i$, $G_{\max}=\max_i G_i$.

\begin{thm}\label{th:extremes}
If $F$ is irreducible, then
\begin{equation}\label{eq:minimum}
              \big(Rr(q)/q,\ D_q G_{\min}\big)
                              \ \Longrightarrow\ (E_1,E_2),
\end{equation}
where $E_1,E_2$ are independent exponentials of mean one.
For every separable $F$ of degree at least two there exist
$0<c<C$ depending only on $F,\sigma$ such that
\begin{equation}\label{eq:largest}
            \Pr\big(c\log R\le R G_{\max}\le C\log R\big)
                                          \longrightarrow1.
\end{equation}
If $F$ is irreducible and its Galois group acts doubly
transitively on the roots, one can take any $C>1$.
\end{thm}

For $T^2+1$ modulo $65$ the distinct differences are
$0,\pm10,\pm16,\pm26,\pm29$ (Figure~\ref{fig:roots}).
The Chinese remainder theorem explains the number nine.
Each of the primes $5,13$ gives two roots and three
differences, and each combination of local differences
occurs. For any irreducible quadratic we obtain $D_q=R^{\log 3/\log 2+o_{\Pr}(1)}$.
The general exponent is strictly between one and two, as
shown in \eqref{eq:diffsize} below. For $R\ge2$ the smallest
gap is the least positive representative in $\cD_q$ divided
by $q$. A fixed integer difference can change its order. For
$F=(T+1)(T+2)$ the minimum gap is always $1/q$ when $q\ge2$.

\begin{figure}[htbp]
\centering
\begingroup\small\setlength{\unitlength}{1pt}
\begin{picture}(409,95)(-33,-15)
  \color{black!60}\linethickness{.4pt}
  \multiput(0,0)(0,42){2}{\line(1,0){364}}
  \multiput(0,-3)(0,42){2}{\line(0,1){6}}
  \multiput(364,-3)(0,42){2}{\line(0,1){6}}
  \put(0,30){\makebox(0,0){$0$}}
  \multiput(364,-12)(0,42){2}{\makebox(0,0){$65$}}
  \color{black}
  \put(-12,42){\makebox(0,0)[r]{$\cR_{65}$}}
  \put(-12,0){\makebox(0,0)[r]{$\cD_{65}$}}
  \put(44.8,42){\color{ink}\circle*{5}}
  \put(44.8,30){\makebox(0,0){$8$}}
  \put(100.8,42){\color{ink}\circle*{5}}
  \put(100.8,30){\makebox(0,0){$18$}}
  \put(263.2,42){\color{ink}\circle*{5}}
  \put(263.2,30){\makebox(0,0){$47$}}
  \put(319.2,42){\color{ink}\circle*{5}}
  \put(319.2,30){\makebox(0,0){$57$}}
  \put(0,0){\color{ink}\circle*{5}}
  \put(0,-12){\makebox(0,0){$0$}}
  \put(0,12){\color{ink}\makebox(0,0){\footnotesize $4$}}
  \put(56,0){\color{ink}\circle*{5}}
  \put(56,-12){\makebox(0,0){$10$}}
  \put(56,12){\color{ink}\makebox(0,0){\footnotesize $2$}}
  \put(89.6,0){\color{ink}\circle*{5}}
  \put(89.6,-12){\makebox(0,0){$16$}}
  \put(89.6,12){\color{ink}\makebox(0,0){\footnotesize $1$}}
  \put(145.6,0){\color{ink}\circle*{5}}
  \put(145.6,-12){\makebox(0,0){$26$}}
  \put(145.6,12){\color{ink}\makebox(0,0){\footnotesize $2$}}
  \put(162.4,0){\color{ink}\circle*{5}}
  \put(162.4,-12){\makebox(0,0){$29$}}
  \put(162.4,12){\color{ink}\makebox(0,0){\footnotesize $1$}}
  \put(201.6,0){\color{ink}\circle*{5}}
  \put(201.6,-12){\makebox(0,0){$36$}}
  \put(201.6,12){\color{ink}\makebox(0,0){\footnotesize $1$}}
  \put(218.4,0){\color{ink}\circle*{5}}
  \put(218.4,-12){\makebox(0,0){$39$}}
  \put(218.4,12){\color{ink}\makebox(0,0){\footnotesize $2$}}
  \put(274.4,0){\color{ink}\circle*{5}}
  \put(274.4,-12){\makebox(0,0){$49$}}
  \put(274.4,12){\color{ink}\makebox(0,0){\footnotesize $1$}}
  \put(308,0){\color{ink}\circle*{5}}
  \put(308,-12){\makebox(0,0){$55$}}
  \put(308,12){\color{ink}\makebox(0,0){\footnotesize $2$}}
  \color{ink}\linethickness{.65pt}
  \multiput(44.8,53)(218.4,0){2}{\vector(1,0){56}}
  \multiput(72.8,64)(218.4,0){2}{\makebox(0,0){$+10$}}
\end{picture}
\endgroup
\caption{Roots of $T^2+1$ and their differences modulo $65$,
in integer units. The numbers above the lower line count
ordered pairs. The two gaps shown by arrows give just one
point at $10$ in the difference set.}
\label{fig:roots}
\end{figure}

\subsect{A joint local law}
For $B=\cR_q$ use $E=\Xi$, and for $B=\cD_q$ use
$E=\Xi-\Xi$. Delete from $B$ the reductions of the integers
belonging to $E$, and denote the resulting set by $B^\circ$.
Keep the normalization $N=|B|$ in each case.
Let $U_1,U_2$ be independent uniform points on $\T$,
independent of $q$. Use $\langle x\rangle$ for the
representative in $(-1/2,1/2]$. For each of the two sets
consider the three configurations
\begin{equation}\label{eq:windows}
   \{Nx/q:x\in B^\circ\},\qquad
   \{N\langle x/q-U_i\rangle:x\in B\}\quad(i=1,2).
\end{equation}
Use the same $U_1,U_2$ for the two sets.

\begin{thm}\label{th:local}
There is a constant $a_0>0$ depending only on $F,\sigma$
such that the six configurations in \eqref{eq:windows} can
be coupled with six Poisson processes of rate one on the line
as follows. Conditional on $(R,D_q)$ the processes have the
product Poisson law. Restrict the configurations and the
corresponding processes to
\begin{equation}\label{eq:width}
       (0,a_0\log N]\quad\text{at zero},\qquad
       (-a_0\log N,a_0\log N]\quad\text{at }U_i.
\end{equation}
With probability tending to one each configuration in these
windows can be matched bijectively to its process with
distances at most $\exp(-(\log\log X)^2/2)$.
\end{thm}

In particular the counts in any fixed disjoint bounded
intervals in these windows converge jointly to independent
Poisson variables of means the interval lengths. Near zero
the restriction to one side is important, as illustrated
by the reflection for $T^2+1$.
The assertion about the Poisson law conditional on the
two sizes leaves room for dependence on the actual modulus.
For fixed windows at a uniform origin, the conditional
probabilities given $q$ of any prescribed vector of counts
converge in probability to the Poisson probabilities.
Indeed the first and second moments of each such conditional
probability converge to the target probability and its square,
by using one and then both origins in Theorem~\ref{th:local}.

To obtain Theorem~\ref{th:first}, use the probability of
no point in $(0,v]$ in the first configuration. The deleted
negative integers, if present, lie near $q$ before dilation,
and $R\to\infty$ in probability by Section~\ref{sec:modules}.
Similarly, \eqref{eq:minimum} follows when $F$ has no
nonnegative integer root and $\Xi-\Xi$ contains no nonzero
integer. An irreducible $F$ has these properties. In fact
an automorphism carrying one root to another at a nonzero
rational distance would add the same displacement at each
iterate, contradicting its finite order.

\begin{cor}\label{cor:spacings}
For each fixed $k\ge1$ the empirical distribution within a
modulus of $(RG_i,\ldots,RG_{i+k-1})$ converges in probability
to that of $k$ independent exponentials of mean one.
More generally, for $1\le k=k(R)\le (a_0/4)\log R$ for large
$R$ and any prescribed sequence of functions $f_R$ bounded
by one and $1$-Lipschitz in the sup norm, we have
\begin{equation}\label{eq:empirical}
     \frac1R\sum_i f_R(RG_i,\ldots,RG_{i+k-1})
       -\int_{[0,\infty)^k} f_R(x)\exp\left(-\sum_{j=1}^k x_j\right)\dd x
                                    \ \longrightarrow\ 0
\end{equation}
in probability. Both conclusions also hold for the cyclic
gaps of $\cD_q$ with $R$ replaced by $D_q$.
\end{cor}

We use the two independent origins to pass to empirical
averages. The law of the gap containing a uniform origin is
biased by its length. Section~\ref{sec:gaps} accounts for
this bias and also gives a more general condition allowing
any $C>1$ in \eqref{eq:largest}. A large gap requires a
void probability estimate on a growing window. We will
need a quantitative estimate in an intermediate model
even though the coupling itself has no asserted rate.

\subsect{Earlier work}
There are two ways to assemble a sequence from congruences.
One can concatenate the lists of roots as the modulus
varies. Hooley \cite{Hoo64} proved equidistribution for
irreducible polynomials in this setting, and Cri\c{s}an
and Pollack \cite[Theorem~1.1]{CP} treat separable
polynomials. For split quadratics see Martin and Sitar
\cite[Theorem~1.4]{MS} and the fixed-frequency asymptotics
of Dartyge and Martin \cite[Theorem~1]{DM}.
Zehavi \cite[Theorem~1.2]{Zeh} studies pairs of roots
with the same denominator, pooled over denominators.
Bordignon, Bortolotto and Kerr \cite[Theorem~2]{BBK}
include a polynomial in the denominator with an irrational
nonconstant coefficient as a second coordinate.

Pooling the roots also gives rise to fine-scale statistics.
For $\mu^2\equiv D\bmod m$ with $D>1$ squarefree, see
Marklof and Welsh \cite[Theorems~1.1 and 1.2]{MW}, Li and Welsh
\cite{LW} for $D\equiv1\bmod4$, and the effective pair
correlation estimate of Krishnan \cite[Theorem~1]{Kri}.
In a pooled list the two endpoints of a gap can come
from different moduli.

Here we keep the lists separate. For sets obtained by
the Chinese remainder theorem, Kowalski and Soundararajan
\cite[Theorem~1.2 and Remark~1.3]{KS} bound mean discrepancy
for individual moduli, with a consequence for the smallest
root. See also their work on Fourier moments and twisted
multiplicativity \cite[Theorem~1.5 and Remark~1.6]{KST}.
A basic example of Poisson spacings within a modulus is the
set of all squares as the number of distinct prime factors
tends to infinity, by Kurlberg and Rudnick
\cite[Theorems~1 and 2]{KR} and Kurlberg
\cite[Corollary~1]{K2}. The criterion of Granville and
Kurlberg \cite[Theorem~1]{GK} for Poisson spacings of
Chinese remainder sets requires, in particular, that
the local mean spacing $p/|B_p|$ in integer units be
$p^{o(1)}$. Our sets at primes have bounded size. We use
the fact that their elements come from a fixed finite set
of algebraic numbers.

\subsect{How the proof works}
For a pair of roots of $T^2+1$, the frequency $(1,1)$ sees the
sum of the two roots. At a prime where they are opposite,
this sum is zero. At a prime where they agree, it is twice
a square root of $-1$. If they are opposite everywhere,
the frequency survives. The pair lies on a line which
cannot enter two small positive intervals at the origin.

Section~\ref{sec:relations} identifies the surviving relations
simultaneously for all the local roots and states a coupling
with a translated torus. This separates the counting argument
from the arithmetic. In Sections~\ref{sec:stopping}
and \ref{sec:statistics} we examine the points on the torus.
Every set of independent characters gives independent points.
We stop an expansion as soon as these characters could force
a later one. At a completely split prime, an affine rule on
two or more roots misses a fixed fraction of choices.
This makes the stopped terms rare even at logarithmic orders.
The order of examination matters. Two roots always determine
their difference, so we examine differences first.

The arithmetic proof starts in Sections~\ref{sec:weyl}
and \ref{sec:selection}. A frequency on the local roots
can have a different algebraic value at every prime.
We keep a fixed number $J$ of the largest primes and
group them by the conjugacy classes of those values.
The remainder of the modulus is allowed to be a small
power of $X$. To take $J$ large we will need explicit
control of that power in terms of $J$.

For the resulting Weyl sum we use the interpolation and
repeated differencing of Hu \cite[Sections~3--8]{Hu}.
We work with a product of fields and retain the progression
at each step. The final progressions have only $X^{o(1)}$
terms. To use the multilinear estimate of Bourgain and
Garaev \cite[Lemma~1]{BG} we first add several reciprocals
from each progression. We control concentration of the
resulting sums by varying an integer coefficient at a pair
of coincident conjugates. A separate argument selects heavy
residue classes to remove an additional phase from the
remainder of the modulus. Sections~\ref{sec:interpolation}--%
\ref{sec:multilinear} give these estimates.

We write $\e(x)=\exp(2\pi i x)$ and $\e_m(x)=\e(x/m)$.
Fractions inside $\e_m$ use inversion modulo $m$. For
probability laws we use total variation distance
$\sup_A |\Pr_1(A)-\Pr_2(A)|$ over measurable events.
A bar over a number denotes its inverse at the indicated
modulus. We use $p^\nu\Vert m$ for exact divisibility and
$\omega,\Omega$ for the number of prime factors without and
with multiplicity. Constants may depend on the fixed polynomial,
the real parameter $\sigma$, and the fixed orders of moments
and intervals under consideration.

\par\Needspace{7\baselineskip}\section{Admissible moduli and local choices}\label{sec:modules}

Throughout, put $L=\log X$, $\ell=\log L$ and
\[
  W_X=\sum_{X<q\le2X}w(q),\qquad
  \lambda=\sum_{j=1}^d\delta_j j^\sigma .
\]
We record the estimates for our sampling measure. They allow us
to discard sets of small probability before taking moments.
We will not require a moment bound on a discarded set.

\subsect{Prime sums}
Both $R$ and $D_q$ are multiplicative functions of $q$ by the
Chinese remainder theorem. The second assertion follows since
each ordered pair of local roots at one prime power can be
combined with any such pair at another. The values of both
functions at prime powers are bounded in terms of $F$. For
$\rho$ this follows from simple lifting away from finitely many
primes. At a fixed prime $p$, an integral B\'ezout identity
for $F,F'$ with nonzero constant on the right bounds $v_p(F')$
at every root modulo a sufficiently high power by a fixed $b$.
Within a residue class modulo $p^{b+1}$, Taylor expansion gives
\[
       v_p(F(x)-F(y))=v_p(x-y)+v_p(F'(x))
\]
for distinct such roots. This bounds their number at every
level. Now use $D_q\le R^2$.

Except at finitely many primes, choose one prime of $K$ over $p$.
The roots in $\F_p$ are obtained by reducing the elements of
$\Xi$ fixed by the corresponding Frobenius. For differences,
reduce the differences of \emph{those fixed roots}. Different
algebraic differences have different reductions outside a
fixed finite set of primes, by taking norms after clearing
denominators. Let $\delta_{j,l}$ denote the proportion of
elements of $\Gal(K/\Q)$ with $j$ fixed roots and $l$
distinct differences of the fixed roots. By Chebotarev in
the fixed field,
\begin{equation}\label{eq:mertens}
   \sum_{\substack{p\le x\\\rho(p)=j,\ D_p=l}}\frac1p
        =\delta_{j,l}\log\log x+O_F(1) \qquad(x\ge3).
\end{equation}
For $K\ne\Q$ one can use the effective theorem of
Lagarias and Odlyzko \cite{LO} in the sharpened form of
Thorner and Zaman \cite[Theorem~1.1]{TZ}. The prime count
for each conjugacy class has error $O_K(x/(\log x)^2)$
from its density times $\operatorname{Li}(x)$ for large
$x$. A possible exceptional zero is fixed below one.
Partial summation gives \eqref{eq:mertens}, and completely
split primes have positive density in dyadic intervals.
For $K=\Q$ use the prime number theorem and Mertens' formula.

\begin{lem}\label{lem:weights}
We have
\begin{equation}\label{eq:mass}
       W_X\asymp X L^{\lambda-1},\qquad
       \sum_{n\le x}\frac{w(n)}n\ll(\log(2x))^\lambda .
\end{equation}
In probability, $\log R/\ell\to\kappa_\sigma$ and
\begin{equation}\label{eq:diffsize}
       D_q=R^{\beta_\sigma+o_{\Pr}(1)},\qquad
       \beta_\sigma=
       \frac{\sum_{j,l\ge1}\delta_{j,l}j^\sigma\log l}
            {\kappa_\sigma}\in(1,2).
\end{equation}
With probability tending to one $\Omega(q)\ll\ell$ and the
product of the exact prime powers $p^u\Vert q$ with $u\ge2$
is $\le\exp(\ell^2)$.
\end{lem}

\begin{proof}
For any nonnegative multiplicative $f$ bounded at prime powers
by a fixed constant,
\begin{equation}\label{eq:euler}
   \sum_{X<n\le2X} f(n)
      \ll \frac X L
           \prod_{p\le2X}\left(1+\sum_{j\ge1}\frac{f(p^j)}{p^j}\right).
\end{equation}
To see this insert $\log n=\sum_{p^j\Vert n}j\log p$ and
sum first over $p^j$ with the cofactor fixed, using
$\sum_{p^j\le z}j\log p\ll z$. Applying \eqref{eq:mertens}
to the product proves both upper bounds in \eqref{eq:mass}.
For the lower bound use squarefree $m$ supported on
admissible primes $\le X^\delta$. The sum of $w(m)/m$ over
these products is $\asymp_\delta L^\lambda$. With these
weights the average of $\log m$ is $O(\delta L)$ for fixed
$\delta>0$ and sufficiently large $X$, by summing
$w(p)(\log p)/p$. Choose $\delta<1/4$ small enough to keep
at least half the mass on $m\le X^{1/3}$. Adjoin a completely
split prime from $(X/m,2X/m]$. There are $\gg X/(mL)$ choices
and the prime is identified by its size. This proves
\eqref{eq:mass}.

For $\mathcal P$ any set of primes and $u$ fixed real, let
$\omega_{\mathcal P}$ count the distinct factors in $\mathcal P$.
We obtain uniformly in $\mathcal P$
\begin{equation}\label{eq:omega}
    \E \exp(u\omega_{\mathcal P}(q))
      \ll_u\exp\left((e^u-1)\sum_{p\le2X,\ p\in\mathcal P}
                                  \frac{w(p)}p\right).
\end{equation}
This follows by marking the Euler product in \eqref{eq:euler}.
Likewise
\[
    \E R^u\ll_u
       \exp\left(\ell\sum_{j\ge1}\delta_j j^\sigma(j^u-1)\right).
\]
The same estimate holds for $D_q^u$, with exponent
$\ell\sum_{j,l\ge1}\delta_{j,l}j^\sigma(l^u-1)$.
Apply Markov's inequality with $u$ small of either sign and
differentiate the exponents at zero. This proves the claimed
concentrations. For $j\ge2$,
$2j-1\le l\le j(j-1)+1$ since a finite subset of a torsion-free
abelian group has at least twice its size minus one distinct
differences. Indeed the subgroup it generates admits a
translation-invariant total order. As $\delta_d>0$,
this gives the strict inequalities in \eqref{eq:diffsize}.

Multiplying $w(p^j)$ by $p^{j/4}$ for $j\ge2$ costs a bounded
factor in \eqref{eq:euler}. The local series still have summable
tails, and $\sum_{p^j\le z,\ j\ge2}j p^{j/4}\log p\ll z$ in the
proof. Thus the product of repeated prime powers has bounded
moment of order $1/4$. In particular the product is at most
$L$ with probability tending to one. Its contribution to
$\Omega(q)$ is then at most $\ell/\log 2$. For the other
primes apply \eqref{eq:omega} with $u=1$.
\end{proof}

Taking logarithms in \eqref{eq:first}, or just using tightness
away from zero and infinity, gives
$\log(q/r(q))=\log R+O_{\Pr}(1)$. Lemma~\ref{lem:weights}
then proves the first assertion of Corollary~\ref{cor:normal}.
For $\sigma=0$, \eqref{eq:mass} allows us to sum the dyadic
estimates up to $X$, with a negligible tail. To pass to a
single set of relative density one, choose increasing thresholds
beyond which the proportion up to $x$ with error in the
exponent exceeding $1/j$ is at most $2^{-j}$. Impose the
$j$th bound between successive thresholds. The sum of the
proportions from $j\ge j_0$ is at most $2^{1-j_0}$ and the
earlier exceptions form a finite set.

\subsect{The small part of a modulus}
Set
\begin{equation}\label{eq:small}
   Z=\exp(\ell^5),\qquad
   m_0=\prod_{\substack{p^\nu\Vert q\\p\le Z}}p^\nu,\qquad
   g=q/m_0.
\end{equation}
We will use the following conditions, with fixed sufficiently
large $C$ and small $c>0$:
\begin{equation}\label{eq:typical}
 \begin{gathered}
     \Omega(q)\le C\ell,\quad L^c\le R\le L^C,\quad
     \log m_0\le\ell^7,\quad \rho(m_0)\le\ell^C,\qquad
     g\text{ squarefree}.
 \end{gathered}
\end{equation}
Their joint probability tends to one by the lemma and
\eqref{eq:omega}, since the prime sum up to $Z$ is $O(\log\ell)$.
In particular $N$ lies between fixed positive powers of $L$
for both sets in Theorem~\ref{th:local}, and
$N_0=|B\bmod m_0|\le \rho(m_0)^2$ is at most a fixed power of
$\ell$. For $m_0=1$ the projection has one element.

\par\Needspace{7\baselineskip}\section{A joint model for the Chinese remainder coordinates}\label{sec:relations}

For the construction, call the conditions \eqref{eq:typical}
the initial restrictions. They depend only on $q$ and $X$.
At every $p>Z$ choose a prime of $K$ over $p$, and denote
by $\Xi_p\subset\Xi$ the roots fixed by its Frobenius.
Use a fixed ordering of $\Xi$ and denote the residue of
$\xi\in\Xi_p$ by $r_{p,\xi}$. The normalized contribution
of this residue in the Chinese remainder theorem is
\begin{equation}\label{eq:local}
              Y_{p,\xi}=\frac{r_{p,\xi}\ov{q/p}}p
                               \pmod1\qquad(p\mid g).
\end{equation}
Order the primes of $g$ by decreasing size. Call
\[
           \cT(q)=\big(m_0,\ g\bmod m_0,\ (\Xi_p)_{p\mid g}\big)
\]
the type. It specifies the list of local alphabets by rank,
without recording the sizes of these primes. In particular
it determines $R$ and $D_q$. The normalized roots are the
sums
\begin{equation}\label{eq:points}
      \frac{x_0\ov g}{m_0}+\sum_{p\mid g}Y_{p,\xi(p)}
                   \pmod1,\qquad
           x_0\in\cR_{m_0},\quad \xi(p)\in\Xi_p.
\end{equation}
A term at modulus one is taken as zero.

On the frequency space of the coordinates in \eqref{eq:local}
define
\begin{equation}\label{eq:relations}
  \cL=\left\{\bh\in\Q^{\sum_{p\mid g}|\Xi_p|}:
       \exists\,u\in\Q,\quad
          \sum_{\xi\in\Xi_p}h_{p,\xi}\xi=u
                                      \text{ for every }p\mid g\right\}.
\end{equation}
The value must be rational and the same at every prime.
Let $\cH$ be the subgroup of the corresponding torus
annihilated by all integral frequencies in $\cL$.
By Smith normal form $\cH$ is a connected torus since the
lattice of relations is saturated. Its annihilator consists
exactly of the integral frequencies in $\cL$.

The model draws a modulus $q'$ with the same law as $q$
and then a vector $\bY'$ uniformly with respect to Haar
measure on $\bY(q')+\cH(q')$. It forms \eqref{eq:points}
with $q'$ and $\bY'$ in place of $q$ and $\bY$. Thus
the small component is unchanged within the type.
Off the initial restrictions we give each modulus a separate
type and use its actual points in the model.

\begin{prop}\label{prop:transfer}
We can couple $q$ and $(q',\bY')$ so that the types agree
and, with probability tending to one,
\begin{equation}\label{eq:coupled}
     \max_{p,\xi}\|Y_{p,\xi}(q)-Y'_{p,\xi}\|_{\T}
                                 \le \exp(-2\ell^2)
\end{equation}
on the initial restrictions. The two prime indices in each
comparison refer to the same rank, and
$\|x\|_{\T}$ denotes distance to the nearest integer.
\end{prop}

We prove the proposition in Section~\ref{sec:selection}.
The moduli $q$ and $q'$ in the coupling can differ.
The model vector conditional on $q'$ has the Haar law
specified above. The corresponding normalized roots, and
also their differences, are matched within $\exp(-\ell^2)$
on the event in \eqref{eq:coupled}, since there are at most
$C\ell$ summands. We keep the labels of the sums even if
two points of the model happen to coincide.

\subsect{Characters of roots and differences}
For either pair $(B,E)$ of Section~\ref{sec:results}
use $E_p=\Xi_p$ or $\Xi_p-\Xi_p$, respectively.
For an element of $\Xi_p-\Xi_p$ take the difference of the
two coordinates from any one representing pair. Two such
representations give the same value throughout the model.
Their difference is a relation with $u=0$ in
\eqref{eq:relations} and vanishes on the actual coordinates.
There is one large-part label
$A=(\eta_p)_{p\mid g}\in\prod_{p\mid g}E_p$ for each choice
on $g$. Denote by $Y_A$ its sum of local coordinates in the
model, using the differences just described for the second
family. In the rest of the probabilistic argument we use $q$
for the modulus \emph{of the model} and work conditionally
on it. The points are
\begin{equation}\label{eq:labels}
             Y_A+\beta_x,\qquad \beta_x=x\ov g/m_0\bmod1,
                 \qquad x\in B_{m_0}.
\end{equation}
Here $B_{m_0}$ is the local set and $t_B=|B_{m_0}|$ is
bounded by a fixed power of $\ell$. There are $N/t_B$
large-part labels.

Each $Y_A$ is a character of $\cH$ plus a constant. We use
the character vectors in the rational vector space obtained
from the character lattice by extending scalars to $\Q$.
Any linearly independent list of these vectors gives
independent uniform circle coordinates, by testing all
nonconstant Fourier coefficients. This also applies after
adjoining independent uniform origins as extra torus factors.
For example $Y_A$ has zero character exactly when all
$\eta_p$ are a common rational number.

\subsect{The small translations}
We will use the following observation for a fixed finite
list of rational numbers $u/v$ in lowest terms with $v>0$.
Suppose a combination of local labels has value $u/v$
at every $p\mid g$, and has small component $x\bmod m_0$.
Its normalized position in the model is fixed at
\begin{equation}\label{eq:offset}
          \frac{u}{vq}+
             \frac{(vx-u)\ov g}{v m_0}\pmod1 .
\end{equation}
Indeed this holds on the actual points by subtracting
$u/(vq)$, dividing the remaining numerator by $g$ and
reducing the quotient modulo $v m_0$. Here $(v,g)=1$.
It holds on the translate because the combination is a
relation in \eqref{eq:relations}. We use the formula for
constant labels and for sums or differences of two labels.
For the latter $x$ is the corresponding sum or difference
of the small components.

Outside a set of moduli of probability tending to zero,
the second term in \eqref{eq:offset}, for every one of
these choices, is zero modulo one or is at distance
$>\exp(-\sqrt\ell)$ from zero. In particular the distinct
$\beta_x$ within each family are separated by this distance.
To prove the assertion, remove the largest prime $P$ of
$q$. By \eqref{eq:typical}, $P\ge X^{1/(C\ell)}>Z$ and
$P$ occurs once. Fix $s=q/P$ and reduce the second term,
omitting $\ov P$, to a fraction of denominator $b\le v m_0$.
For $b>1$ the offending unit classes of $P\bmod b$ have
proportion at most $2\exp(-\sqrt\ell)b/\varphi(b)$, by
counting possible nonzero numerators.
We have $b/\varphi(b)\ll\ell^{O(1)}$ and
$b\ll\exp(\ell^7)$. Whenever such a $P$ is possible,
$\log(X/(s b))\gg L/\ell$. The Brun--Titchmarsh inequality
\cite{MV}, in the form recalled in \cite[(1.2)]{XZbtI},
bounds the number of primes in one reduced class up to
$2X/s$ by $O(X/(s\varphi(b)\log(2X/(sb))))$.
Thus the number in all offending classes in $(X/s,2X/s]$
is $\ll\exp(-\sqrt\ell)\ell^{O(1)}X/(sL)$. There are only
$\ell^{O(1)}$ small choices and $w(P)\ll 1$. Summing over
$s$ and using \eqref{eq:mass} bounds the probability by
$O(\exp(-\sqrt\ell)\ell^{O(1)})$.

Throughout Sections~\ref{sec:stopping}--\ref{sec:gaps}
we impose these separation conditions, the initial restrictions
and the presence of at least $c_0\ell$ completely split
primes in $g$. The last holds with probability tending to
one for $c_0>0$ sufficiently small by
\eqref{eq:mertens} and \eqref{eq:omega}.

\par\Needspace{7\baselineskip}\section{Stopping before a dependence}\label{sec:stopping}

To estimate the probability of a long empty interval one
would like to expand a product of the indicators that each
label misses the interval. A difficulty with truncation at
a fixed order is the large number of terms after a dependence
has occurred. We stop earlier, when the characters already
examined could force a later one. For the joint law we use
the same argument with marked points in place of indicators.

\begin{lem}\label{lem:stop}
Let $Z_i$ be random measures, each zero or a single point
mass, on a common measurable space, with $p_i=\Pr(Z_i\ne0)$.
The indices form a finite ordered set. Attach a nonzero
vector $v_i$ in a rational vector space to each index.
Suppose the $Z_i$ are independent on every linearly
independent set of vectors. Let $\cB_j$ consist of the
independent sets of $j$ indices whose span contains a
vector at an index \emph{later than every index of the set}.
For $k\ge1$ the total variation distance between the law
of $\sum_i Z_i$ and its law with fully independent terms
of the same marginals is at most
\begin{equation}\label{eq:stop}
       2\sum_{j=1}^{k-1}\sum_{I\in\cB_j}\prod_{i\in I}(2p_i)
                    +2\frac{(2\sum_i p_i)^k}{k!}.
\end{equation}
\end{lem}

\begin{proof}
Test by a measurable function $|f|\le1$ of the sum.
Let $T_i f(z)=f(z+Z_i)$, $\Delta_i=T_i-1$.
Starting with all indices, use the identity
\[
           \prod_{i>l}T_i
                       =1+\sum_{i>l}\Delta_i\prod_{h>i}T_h .
\]
Stop a branch before expanding the remaining product if
the set $I$ already chosen is in $\cB_{|I|}$ or has reached
size $k$. Every extension made is independent. Use the same
tree for the two laws, evaluating at $z=0$. All terms from
the identity operator on the right have equal expectations.
At a stopped branch the expression vanishes if some chosen
$Z_i$ is zero and has absolute value $\le2^{|I|}$ even with
the remaining translations. Thus its expectation under each
law is bounded in absolute value by $\prod_{i\in I}(2p_i)$.
Each set is visited at most once by the ordering. Summing
gives \eqref{eq:stop}.
\end{proof}

\subsect{The order of the labels}
We will use indices attached to a family $E=\Xi$ or
$\Xi-\Xi$, a large-part label $A=(\eta_p)_p$ and an origin
$o=0,1,2$. Use $U_0=0$ and take $U_1,U_2$ as in
Section~\ref{sec:results}. Use the vector of the character
of $Y_A-U_o$. Its origin component is recorded by
$e_o$ with $e_0=0$, $e_1,e_2$ the two unit vectors.
For now permit any subcollection of these indices with
the following conventions.
\begin{itemize}
\item Omit zero vectors. List the differences before the
roots, so that a later alphabet has cardinality at most
that of each earlier alphabet.
\item At the fixed origin, if a rational reflection
$\eta\mapsto c-\eta$ preserves $E$, use at most one label
from each pair related by this reflection at every prime.
There is at most one such reflection for a finite set.
It preserves each $E_p$, by commutation with Frobenius
in the case of roots and by symmetry in the case of
differences.
\end{itemize}
We will also allow a bounded number of primes of $g$ to
be omitted from the labels and sums $Y_A$, in which case
we use only the family of roots at moving origins.

A vector indexed by $(A',o')$ belongs to the span of $j$
chosen vectors if and only if there are rational numbers
$c,\lambda_1,\ldots,\lambda_j$ with
\begin{equation}\label{eq:affine}
        \eta'_p=c+\sum_{i=1}^j\lambda_i\eta_{p,i}
                     \quad\text{at each retained prime},\qquad
                   e_{o'}=\sum_i\lambda_i e_{o_i}.
\end{equation}
If primes have been omitted, add $c=0$, since the frequency
at each omitted prime is zero. This criterion is precisely
\eqref{eq:relations}, after clearing denominators.

In the random number partitioning problem, the rank
count of Borgs, Chayes, Mertens and Nair
\cite[Lemma~3.8, especially (1) and (4)]{BCMN} uses the
absence of at least one sign pattern in the columns of a
matrix of independent rows when they force another row.
For $j$ growing with $\log R$, a single missing pattern
in $2^j$ would give little information. We will instead
exclude a proportion of all patterns bounded below
independently of $j$.

\begin{lem}\label{lem:rank}
There are constants $\delta,\beta>0$ depending only on
$F,\sigma$ such that the following holds for
$1\le j\le\delta\log R$. Specify the family and origin of
each of $j$ ordered indices, and let their labels vary.
The proportion of all unrestricted label choices giving
$j$ independent vectors from our collection with a later
vector in their span is $\ll R^{-\beta}$. In the denominator
all labels are counted before any exclusions or pairing.
The bound also holds when a fixed number of primes is
omitted as above, for $X$ sufficiently large in terms of
that number.
\end{lem}

\begin{proof}
Draw the labels independently, with replacement. This
means independent uniform local choices at every prime
and position. Fix the family and origin of a possible
later index, at cost at most six. For independent
initial vectors, \eqref{eq:affine} has rank $j+1$ in the
unknowns $(c,\lambda_1,\ldots,\lambda_j)$. Indeed a vector
in the homogeneous kernel gives a relation between the
chosen characters, then $c=0$. Expand the algebraic
equations in a rational basis of $K$. There are at most
$C_1\log R$ scalar equations since $\Omega(q)\ll\ell$
and $\log R\asymp\ell$.

Choose $j+1$ determining equations and a target label value
at each prime used in them. There are at most
\begin{equation}\label{eq:pivots}
                  \binom{\lceil C_1\log R\rceil}{j+1}
                                     (d^2)^{j+1}
\end{equation}
choices. Reveal only the data at the primes used. Discard
singular systems. This fixes the coefficients, and we can
check the origin condition immediately. We still have
independent choices at all other primes, since we are
taking a union bound over the determining systems.

At a remaining completely split prime, consider the affine
map from the product of the $j$ alphabets to $K$ on the
right of \eqref{eq:affine}. We show that for a genuine
extension it misses the target alphabet $E'$ on a
proportion at least $d^{-4}$ of the inputs.
\begin{itemize}
\item If all $\lambda_i$ vanish, the target would have to
be a constant label at the fixed origin, of zero character.
\item With at least two nonzero coefficients, fix all but
two such entries. Each of the two alphabets has cardinality
at least $|E'|$ by the ordering. Their scaled sum has at
least $2|E'|-1>|E'|$ values by the sumset bound of
Section~\ref{sec:modules}. At least one of at most $d^4$
pairs fails.
\item With one nonzero coefficient a strictly larger alphabet
cannot map into $E'$ by an affine injection. At equal size
the alphabets coincide since $|\Xi-\Xi|>|\Xi|$. An affine
permutation with rational multiplier is the identity or a
reflection. Indeed an iterate fixes two distinct points,
so the multiplier has finite order in $\Q^\times$, and
a translation preserving a finite set is trivial. The
identity would give the very same label and origin. A
reflection requires both origins to be fixed by the last
condition in \eqref{eq:affine}. The pair convention then
again rules out a later index.
\end{itemize}
There are at least $c_2\log R-j-1$ completely split primes
still available, for a fixed $c_2>0$. Multiply
\eqref{eq:pivots} by $(1-d^{-4})^{c_2\log R-j-1}$.
The logarithm of \eqref{eq:pivots} is
$O(\delta\log(1/\delta))\log R+o(\log R)$ by
$\binom{m}{l}\le(em/l)^l$. Taking $\delta$ small gives the
bound.
\end{proof}

For the order in this proof one can look again at the four
roots modulo $65$. If the indices of two roots were examined
first, their difference would already lie in their span.
With differences first, a map from two copies of the root
alphabet to the larger difference alphabet never has to
be tested at a stopping step.

\par\Needspace{7\baselineskip}\section{Poisson processes on growing windows}\label{sec:statistics}

We apply Lemmas~\ref{lem:stop} and \ref{lem:rank} to the
six windows of Theorem~\ref{th:local}, treating them as a
disjoint union with each window carrying its family and
origin. First we work in the conditional Haar model.
Write $\Delta=\exp(-3\ell^2/4)$. At the fixed origin use
the slightly shorter window $(\Delta,a_0\log N]$ in the
dilated coordinates.

\subsect{One index gives at most one point}
For a moving origin $U_o$ each large-part label $A$ gives
one index. The points in its window come from the variable
$Y_A-U_o$ shifted by the $t_B$ small translations $\beta_x$
in \eqref{eq:labels}. By their separation, at most one
of these points is in the window. The variable is uniform,
so we have a measure which is zero or one point mass, of
mean intensity $t_B/N$ per unit of length in the window.

At the fixed origin, a zero character means that the
$\eta_p$ are all a common rational number $u/v$ in $E$.
By \eqref{eq:offset}, for each small choice $x$ the point
is either away from this window by separation or the
second term there vanishes modulo one. In the latter
case $v=1$ and the point is the reduction of $u$, which
we delete. Conversely every reduction of an integer of $E$
present in $B$ has this constant label at the large primes,
by faithful reduction of the distinct elements of $E$.
We may therefore omit all zero characters, at most $|E|$
large-part labels. Each label of nonzero character individually
gives intensity $t_B/N$ as above.

If there is a reflection about $u/(2v)$ preserving $E$,
group every label $A$ at the fixed origin with its reflection
$A^*$. A fixed label of the reflection would have zero
character and has already been excluded. By \eqref{eq:offset}
the sum of the positions, before dilation and with small
choices $x,y$, is
\begin{equation}\label{eq:reflection}
        \frac{u}{vq}+
             \frac{(v(x+y)-u)\ov g}{v m_0}\pmod1 .
\end{equation}
For two points in the shortened positive window the second
term must vanish by separation. Their real sum would then
be $u/(vq)$, impossible since both exceed $\Delta/N$.
Thus the pair gives one index, with at most one point in
the window and intensity $2t_B/N$. Its measure is a function
of the uniform coordinate of either representative by
\eqref{eq:reflection}. Without a reflection each label gives
its own index. This proves the pair convention of
Section~\ref{sec:stopping} without losing any points of
the shortened windows.

Each measure constructed this way is a function of its
individual character and a fixed translation. Hence they
are independent on every linearly independent set of
vectors. We can apply the stopped expansion.

\subsect{Error in the independent approximation}
For each of the six family and origin choices there are
$N/t_B$ unrestricted labels, and every index formed from
them has
\[
                  2p_i\le 8a_0 t_B(\log N)/N .
\]
Thus $2\sum_i p_i\le C_3 a_0\log R$ with an absolute
constant $C_3$, since $R\le N\le R^2$. For
$1\le j\le\delta\log R$, Lemma~\ref{lem:rank} gives
\[
          \sum_{I\in\cB_j}\prod_{i\in I}(2p_i)
                    \ll R^{-\beta}\frac{(C_3 a_0\log R)^j}{j!}.
\]
Indeed for fixed families and origins one can sum over
all unrestricted labels using the preceding bounds for
$2p_i$. Then sum over the six possibilities in each position.
Each stopping set has been counted in all $j!$ orders,
since the test for a later index only uses the set.

Take $k=\lfloor\delta\log R\rfloor$ in Lemma~\ref{lem:stop}.
The total variation error is
\[
          \ll R^{-\beta}\exp(C_3 a_0\log R)
                          +(e C_3 a_0\log R/k)^k .
\]
For $a_0$ sufficiently small this is $O(R^{-c_4})$ with
$c_4>0$. Independent terms of the indicated laws can in
turn be replaced by independent Poisson processes of the
same intensities at cost $O(\sum_i p_i^2)=R^{-1+o(1)}$.
Indeed a Bernoulli and a Poisson variable of mean $p_i$
agree except with probability $O(p_i^2)$ under a suitable
coupling, and when both equal one we can use the same
uniform point in the window.

At moving origins the resulting total intensity is one in
each window. At the fixed origin at most $O(t_B/N)$ per
unit of length is missing because of the constant labels.
Adding independent Poisson processes to make up the
deficit costs $R^{-1+o(1)}$ in variation. Restoring the
short part $(0,\Delta]$ costs $O(\Delta)$ for both the
Poisson and the model processes, by the mean count for the
nonzero characters. Constant characters remaining after
the integer deletions are separated from zero. We have
proved a bound $O(R^{-c_5})$ with some $c_5>0$ for the
joint total variation error in the model.

We record a uniformity needed for large gaps. At the two
moving origins for roots, we may omit a fixed number of
large primes from \eqref{eq:labels}, keeping just one
choice at each. This introduces a common translation which
can be suppressed since the origins are uniform. Replace
$R$ in the normalization by the remaining number $R'$ of
labels including the small choices. Then $R'\asymp R$
and $t_B$ is unchanged. The last assertion of
Lemma~\ref{lem:rank} and the same proof give
\begin{equation}\label{eq:twoorigins}
 \begin{gathered}
   \text{error in total variation at the two moving origins }
       \ll R^{-c_5}\\
   \text{on windows of length at most }a_0\log R
                    \text{ in units of }1/R'.
 \end{gathered}
\end{equation}
We may use the same $a_0,c_5$ for any fixed number omitted,
for $X$ sufficiently large. Here the number omitted is
fixed before $X$, and the primes omitted may be chosen
from the modulus before the Haar draw.

\subsect{Returning to actual roots}
Conditional on the model modulus, couple the six processes
to independent Poisson processes by equality in the
windows except on an event of probability $o(1)$. Extend
the Poisson processes independently outside the windows.
On the exceptional moduli, whose probability tends to zero,
we can use independent Poisson processes without any matching.

Use Proposition~\ref{prop:transfer} to couple the actual
and model coordinates, adjoining two independent uniform
origins independent of both before the Poisson coupling.
The latter coupling can be sampled conditionally on the
model observations. The two sizes $R,D_q$ agree across
the first coupling since they are determined by the common
type. Hence the six processes have product Poisson law
given these sizes. The integer deletions in the two
configurations correspond label by label. The matched points
move by at most $N\exp(-\ell^2)<\Delta$ after dilation
with probability tending to one. In the model the expected
counts in $\Delta$-neighborhoods of the endpoints are
$O(\Delta)$ by the uniform coordinate laws and the exclusion
or separation of constant labels. This also applies just
to the left of zero on the circle. With probability tending
to one no point crosses a window boundary. This proves
Theorem~\ref{th:local}.

\par\Needspace{7\baselineskip}\section{Consecutive gaps and the largest gap}\label{sec:gaps}

We first use the two moving origins to sample gaps starting
at a point. Then we estimate void probabilities in the
model before transferring the largest gap to actual roots.

\subsect{Removing the length bias}
Work on the circle of length $R$. From a uniform origin
take the first point to the right, and the next $k$ gaps
starting there, denoted by the vector $V$. Let $H$ be the
length of the gap containing the origin.
The mean over the origin of $f_R(V)/H$ is exactly the
empirical mean in \eqref{eq:empirical}, since each point
is selected with probability its preceding gap divided by
$R$. In particular the mean of $1/H$ is one.

Truncate the weight to $w_T(H)=\min(T,1/H)$ for fixed
$T\ge1$. With probability tending to one the Poisson
windows at both moving origins contain the required points
on both sides, since $k\le(a_0/4)\log R$ and the mean
count on each side is $a_0\log R$. In the Poisson law the
gap containing zero has length $E+E'$ for two independent
exponentials of mean one. The following gaps are independent
of these and of one another, with the same exponential law.
Under the coupling, ordered positions in a window are also
matched within the stated bound, since sorting cannot
increase the maximum error. No Poisson point lies within
that bound of zero with probability tending to one.
Thus the corresponding gaps differ by $o(1)$ in sup norm.
The function $w_T$ extended at zero is $T^2$-Lipschitz.

Write $m_R$ for the integral in \eqref{eq:empirical} and
$b_T=\E w_T(E+E')$. For the two origins the expectation of
the product of the centered tests
\[
                        w_T(H)f_R(V)-b_T m_R
\]
tends to zero. Indeed these tests are bounded, the Poisson
counterparts are centered and independent given $R$, and
the difference of the tests tends to zero in probability.
For real-valued tests the actual product expectation is the
second moment of the conditional mean of the centered test
given $q$, by independence of the origins. This proves
convergence in probability of the truncated empirical mean
to $b_T m_R$ in the sense of a vanishing difference.
For complex functions use real and imaginary parts.
With $f_R=1$ the same argument bounds the error of truncation
by $1-b_T+o_{\Pr}(1)$ for any of the stated functions.
Finally $b_T\to1$ since $\E(1/(E+E'))=\int_0^\infty e^{-x}\dd x=1$.
This proves \eqref{eq:empirical}. For fixed $k$, convergence
on a countable convergence-determining family of bounded
Lipschitz functions gives the empirical weak limit in
probability. The proof for differences is identical.

\subsect{Measuring the empty intervals}
Return to the Haar model on the unit circle. Use all the
roots or omit a fixed number of primes as in
\eqref{eq:twoorigins}, leaving $R'$ points. Denote by $D(s)$
the measure of origins for which the next interval of length
$s$ is empty. For a sufficiently small fixed
$0<a_1<\min(a_0,c_5/4)$ we have
\begin{equation}\label{eq:void}
                D(s)=\exp(-R's)(1+o_{\Pr}(1))
                    \qquad(0\le R's\le a_1\log R).
\end{equation}
This holds uniformly for the choice of $s$ made from the
modulus before the Haar draw. Indeed in the conditional
model the first two moments are
$\exp(-j R's)+O(R^{-c_5})$ for $j=1,2$ respectively, by
using $j$ independent origins in \eqref{eq:twoorigins}.
The error is $o(\exp(-2R's))$. This proves \eqref{eq:void}
by the second moment bound. In particular with $R'=R$ and
$s=a_1\log R/R$ an empty interval of length $s$ exists
with probability tending to one.

\subsect{Adding back two choices per prime}
For the upper bound choose $k$ fixed with $2^k a_1>3$.
Omit $k+1$ completely split primes of $g$, leaving
$R'=R/d^{k+1}$ points. For $k$ of those primes we will
restore two choices of root. Keep just one choice at the
last prime. Up to translation, this gives $k$ independent
uniform shifts independent of the initial configuration.
Indeed in any relation among the retained coordinates
and these shifts, the common rational value in
\eqref{eq:relations} must be zero because the last prime
is absent. The coefficient on each shift must then be
zero since the difference of the two algebraic roots
there is nonzero. This is the asserted independence
by Fourier coefficients.

Take $s=a_1\log R/R'$ and start with $D_0=D(s)$ for the
initial family. Each step adds a copy of the previous
family shifted by a uniform point $U$. If the old set
of empty origins is $A$, the new one is $A\cap(A+U)$
up to translation. Thus the new measure $D_i$ has
conditional mean $D_{i-1}^2$. By Markov's inequality,
except with probability at most $k/\log R$, all steps
satisfy $D_i\le(\log R)D_{i-1}^2$. This includes the case
$D_{i-1}=0$. By \eqref{eq:void}, with probability tending
to one we therefore have
\[
                D_k\le(\log R)^{2^k-1}D_0^{2^k}
                          \le R^{-2}.
\]
A gap of length $G>s$ contributes at least $G-s$ to $D_k$.
Restoring the other points can only reduce the largest gap.
The matching in Proposition~\ref{prop:transfer} changes the
largest gap by at most $2\exp(-\ell^2)$ with probability
tending to one, as seen by shortening a void interval at
both ends. Since $R\le L^C$, the lower and upper bounds
give \eqref{eq:largest}.

\subsect{When all the choices can be restored}
Here is a sufficient condition for any upper constant
$C>1$. Suppose a Frobenius class of positive density fixes
a set $S\subset\Xi$ of $h\ge2$ roots with the following
properties.
\begin{enumerate}
\item $\operatorname{span}_{\Q}(S-S)\cap\Q=\{0\}$.
\item Split $S$ into two nonempty parts $B,C'$ with
\begin{equation}\label{eq:separation}
   y-x\notin\operatorname{span}_{\Q}
            \big((B-B)\cup(C'-C')\big)
                          \quad(x\in B,\ y\in C').
\end{equation}
Require that such a split is possible recursively within
each part of size at least two, down to singletons.
\end{enumerate}
The conditions are stable under conjugation.
Choose $k$ fixed with $(1+\eps/2)h^{-k}\le a_1$.
Omit $k$ primes of this type, available with probability
tending to one by \eqref{eq:mertens} applied to the
Frobenius class and \eqref{eq:omega}. Now $R'=R/h^k$.

For a translation-invariant statistic use only the local
differences from a reference root at each prime.
By property 1, every relation on these differences must
have common rational value zero at a selected prime,
and hence everywhere. The blocks of local differences
are therefore independent across primes in the Haar model.
Within a selected prime, \eqref{eq:separation} implies
that the relative shift between a reference copy from
each part is uniform conditional on the internal
differences of the two parts. This follows by the same
character criterion, since any nonzero integral multiple
of the cross difference is outside their span.

Restore all $h$ choices at one prime by forming unions
along the splitting tree. At each union, condition only on
the family before restoring this prime and on the internal
differences of the two parts. The conditional mean of the
new void measure is the product of the void measures of
the two parts, by uniformity of the relative shift.
Markov's inequality bounds the probability of exceeding
$\log R$ times that product by $1/\log R$. Apply this
estimate separately at every node and take a union bound,
without conditioning on success at any other node. Thus
the void measure after this prime is at most
$(\log R)^{h-1}$ times the $h$th power of the preceding
one except with probability at most $(h-1)/\log R$.

For $s=(1+\eps/2)\log R/R$ use \eqref{eq:void} to start.
After $k$ primes, with probability tending to one,
\[
            D_k\le(\log R)^{h^k-1} D_0^{h^k}
                             \le R^{-1-\eps/4}.
\]
The bound $G_{\max}\le s+D_k$ in the model and the same
matching prove the assertion with $C=1+\eps$.

For irreducible $F$, differences of roots have trace zero
from $K$, giving property 1. Property 2 holds for affinely
independent sets, and also, for instance, for the four
roots $\pm u,\pm v$ of $T^4+1$. Here $u,v$ are independent
over $\Q$. The two pairs $\{u,v\}$ and $\{-u,-v\}$ have
parallel internal differences and the relative shift is
outside that line. Finally, for a doubly transitive group
all the roots are affinely independent. Indeed the
commutant of the complex permutation representation has
dimension two, since its matrices are constant on the
diagonal and off the diagonal separately. By complete
reducibility the subspace of coordinate sum zero is
irreducible. A nonzero rational affine relation would
generate that whole subspace over $\Q$ under the Galois
action, forcing all differences to vanish. We may thus
use the completely split primes. This finishes
Theorem~\ref{th:extremes}.

\par\Needspace{7\baselineskip}\section{A Weyl sum for several fields}\label{sec:weyl}

We now turn to the analytic estimate. The reason for using
several fields is visible even for $(1,1)$ and $T^2+1$.
To describe the sum of two roots one needs both the rational
value $0$ and the conjugate values $2\sqrt{-1},-2\sqrt{-1}$.
For a general frequency the values vary with the frequency.
We will use fixed generators for their fields and interpolate
the values separately.

\subsect{Data}
Fix a finite Galois extension $K/\Q$ of degree $D$, a bound
$n_*\ge2$, and an integral primitive element for each subfield,
including $\Q$. Consider a list $K_i\subset K$ with generators
$\tau_i$, degrees $d_i=[K_i:\Q]$ and
\[
                        2\le n=\sum_i d_i\le n_* .
\]
Repetitions of a field are allowed. Prescribe
$\xi_i\in\Z[\tau_i]$ with coefficients of absolute value
$\le \exp(C_4\ell^2)$ in the power basis, where $C_4$ is fixed.
Assume the $n$ values of $\xi_i$ under the embeddings of
the respective fields are pairwise distinct. Fix a positive
integer $a$.

Use $m\sim M$ for $M<m\le 2M$. For $m_i\sim M_i$, coprime
to $a$ and the discriminants of the chosen generators, take
any root $\zeta_i$ modulo $m_i$ of the minimal polynomial
of $\tau_i$. This gives a ring homomorphism
\[
     \pi_i:\Z[\tau_i]\to\Z/m_i\Z,\qquad
                \pi_i(\tau_i)=\zeta_i.
\]
Write $z_i=\ov a\pi_i(\xi_i)\bmod m_i$. Require
$\Omega(m_i)\le C_4\ell$. Put
\begin{equation}\label{eq:sizes}
     m=\prod_i m_i,\qquad M=\prod_i M_i,\qquad
     X^{1/2}\le M\le 2X,\qquad H_i=M_i^{1/d_i}.
\end{equation}
Order the components so that $H_i\ge H_1$.

\subsect{How large a cofactor is allowed?}
We will use short prime variables to difference the phase,
and leave a further cofactor $c$ with an arbitrary residue.
The short primes lead to a count of sums of reciprocals
modulo divisors of an interpolation determinant. We will
obtain a fixed exponent $\gamma$ in this count. In the
last multilinear sum, the extra information needed per
variable to handle $c$ has at most $c^{n_*}$ possible values.
The next choice ensures that this fits within the saving
available from $\gamma$. Define
\begin{equation}\label{eq:constants}
 \begin{gathered}
   J_*=100D^2(n_*+1)^2,\quad
   \beta=\frac1{8J_*\binom{n_*}{2}},\qquad
   \eta=\frac{\beta}{1000D},\quad\gamma=\frac{\eta}{5},\\
   \delta_*=\frac{\gamma}{1000 n_*^2}.
 \end{gathered}
\end{equation}
In particular $\delta_*\gg_D n_*^{-6}$. The choice of prime
scales below need only be made for each
fixed $D,n_*$.

\begin{thm}\label{th:weyl}
There are a positive integer $b\ge2$ and $\theta_0>0$ depending
only on $D,n_*$ such that the following holds for any fixed
$0<\theta\le\theta_0$. Write
\begin{equation}\label{eq:exps}
  \alpha=\frac{\theta}{4(b+1)},\qquad
  T=L^{1-2(b+1)\theta},\qquad U=L^{1-4(b+1)\theta}.
\end{equation}
We take $20(b+1)\theta_0<1$. Require
\begin{equation}\label{eq:scales}
    \log H_1\ge L^{1-\alpha},\qquad
    L^{1-(2j+1)\alpha}\le\log P_j\le L^{1-2j\alpha}
                       \quad(1\le j\le b).
\end{equation}
Fix a positive integer $c$ and a residue $z_c\bmod c$ with
\begin{equation}\label{eq:cofactor}
                c\le X^{\delta_*},\qquad
                 \prod_{\substack{p^e\Vert c\\e\ge2}}p^e\le e^U.
\end{equation}
For each prime
$p_j\sim P_j$ prescribe any residue $y_j(p_j)$ modulo
$p_j$ depending only on the prime and its index. Require
$c$, all the $m_i$ and all the $p_j$ to be pairwise coprime.
Write $P=\prod_j p_j$ and let $z\bmod mcP$ be given by
the residues $z_i,z_c,y_j(p_j)$.

For arbitrary weights of absolute value at most one,
uniformly with the above conventions, we have
\begin{equation}\label{eq:weyl}
  \left|\sum_{\bm,\,\boldsymbol\zeta,\,\bp}
     f(\bm,\boldsymbol\zeta)\prod_{j=1}^b f_j(p_j)
                      \,\e_{mcP}(z)\right|
              \ll M\prod_{j=1}^b P_j\,\exp(-c_1 U)
\end{equation}
for a constant $c_1>0$. The constants here may depend on all
fixed data. One may impose an interval restriction on $mcP$.
\end{thm}

The theorem is proved in Sections~\ref{sec:interpolation}--%
\ref{sec:multilinear}. The sum is over the generator roots,
so it includes their possible multiplicities in the projected
values $z_i$. In particular we need no uniform bound on the
index of $\Z[\xi_i]$ in the ring of integers.

\subsect{Separating inequalities}
We record the elementary separation used also in the next
section. Suppose positive integral variables have product
$u\le X^{C_5}$ and we wish to impose $u\le y$, with $y$
a half-integer in $[1,X^{C_5}+1]$. In the truncated Perron
integral
\[
       \frac1{2\pi i}
        \int_{1/L-iV}^{1/L+iV}(y/u)^s\,\frac{\dd s}{s}
\]
the error is $O(X^{C_5}/V)$ by inversion and integration by
parts on the tails, since $|\log(y/u)|\gg X^{-C_5}$.
Choosing $V$ a sufficiently large fixed power of $X$ gives
arbitrarily small power error and costs $O(L)$ in integrated
absolute coefficients. The same proof with $y$ a variable
shifted by $1/2$ separates an ordering of integer variables.
The real parts of the powers cost bounded factors. Thus
finitely many such inequalities can be separated for a loss
$L^{O(1)}$ and negligible error in our sums. In
\eqref{eq:weyl} the trivial sum of the absolute weights is
$\ll M(\prod_j P_j)L^{O(1)}$ by the bound on $\Omega(m_i)$,
so we can absorb this loss by decreasing $c_1$.

\par\Needspace{7\baselineskip}\section{Keeping the largest primes separately}\label{sec:selection}

We deduce Proposition~\ref{prop:transfer} from
Theorem~\ref{th:weyl}. A frequency on the entire list of
local roots may involve $O(\ell)$ different algebraic
values up to conjugacy. The cofactor allowance in
\eqref{eq:cofactor} will let us work with a bounded number
at a time.

\subsect{Cutting off after the first $J$ primes}
Use the splitting field $K$ of $F$, $D=[K:\Q]$.
Take $J\ge2$ fixed and large, $n_*=DJ$ and
$\delta_*$ from \eqref{eq:constants}. Denote by
$Q_1>\ldots>Q_J$ the $J$ largest prime divisors of $q$.
Require that they exist and
\begin{equation}\label{eq:top}
    Q_J\ge X^{\rho_J},\quad \rho_J=\exp(-J^2),\qquad
    Q_2\ge X^{2\delta_*},\qquad
    d_0=q/(Q_1\cdots Q_J)\le X^{\delta_*}.
\end{equation}
We also impose the initial restrictions \eqref{eq:typical},
so these prime divisors occur once for sufficiently large $X$.

The probability lost tends to zero as $X\to\infty$ followed
by $J\to\infty$. To see this, the sum of $w(p)/p$ over
$X^z<p\le2X$ is $\lambda\log(1/z)+O(1)$ for fixed
$0<z<1$ and large $X$, with an absolute error depending
only on $F,\sigma$. Use \eqref{eq:omega} with $u=-1$
and $z=\rho_J,2\delta_*$ for the first two size conditions.
For example the probability of fewer than $J$ factors
above $X^{\rho_J}$ is
$\ll\exp(J-(1-e^{-1})\lambda J^2)$. With $u=1$ the
probability of more than $J$ factors above $X^{1/J^8}$
is $\ll e^{-J}J^{O(1)}$. Otherwise $\log d_0$ is bounded
by the contribution to $\log q$ of primes $\le X^{1/J^8}$.
For $0<z\le1/4$ this contribution up to $X^z$ has mean
$\ll zL+1$. Indeed for exact powers $p^l\le X^{1/2}$ use
\eqref{eq:mass} on the cofactor and sum $l(\log p)/p^l$.
Larger powers contribute $o(1)$ by $w(q)\ll_\eps X^\eps$
and $\sum_{p\le X^z}\sum_{p^l>X^{1/2}}p^{-l}\ll X^{z-1/2}$.
Markov's inequality now suffices since
$J^{-8}/\delta_*\ll_D J^{-2}$.

For the given $J$, take $b,\theta$ as in
Theorem~\ref{th:weyl} and $\alpha$ as in \eqref{eq:exps}.
Require at least one prime divisor of $q$ in each range
$I_j$ defined by
\begin{equation}\label{eq:auxranges}
    L^{1-(2j+3/4)\alpha}<\log p<L^{1-(2j+1/4)\alpha}
                                        \qquad(1\le j\le b).
\end{equation}
For $X$ sufficiently large in terms of $J$, these ranges
lie above $Z$ and below $X^{\rho_J}$. Each has weighted
harmonic prime sum at least a fixed positive multiple
of $\ell$, so \eqref{eq:omega} gives these requirements
with probability tending to one for fixed $J$.
Let $\cG_{J,X}$ be the set defined by all the conditions
of this subsection. We have proved
\begin{equation}\label{eq:trim}
           \lim_{J\to\infty}\limsup_{X\to\infty}
                            \Pr(q\notin\cG_{J,X})=0 .
\end{equation}

\subsect{The Fourier estimate}
Fix the ordered list $(\Xi_p)_{p\mid g}$ in the type.
In particular the frequency slots and the subspace $\cL$
are fixed. Take an integer vector $\bh\notin\cL$ with
$\max|h_{p,\xi}|\le\exp(20\ell^2)$. For any complex
weight $|\psi(m_0,g\bmod m_0)|\le1$, we claim
\begin{equation}\label{eq:transfer}
 \left|\sum_{\substack{q\sim X,\ q\in\cG_{J,X}\\
                    \text{specified list}}}
        w(q)\psi(m_0,g\bmod m_0)\,\e(\bh\cdot\bY(q))\right|
                                  \ll_J X\exp(-\ell^5/3).
\end{equation}

At each prime of $g$ we have an algebraic value
$\sum_{\xi\in\Xi_p}h_{p,\xi}\xi$ fixed by the chosen
Frobenius. These values are specified by rank.
Group the first $J$ primes by the Galois orbits of their
values. For each orbit choose a representative $\eta$
and use its field $K_i=\Q(\eta)$ and the generator
$\tau_i$ fixed in Section~\ref{sec:weyl}. Each conjugate
of $\eta$ specifies a conjugate of $\tau_i$ since their
stabilizers agree. The total degree of the list is at most
$DJ$. Take a fixed positive integer $a$ so that $\xi_i=a\eta$
belongs to $\Z[\tau_i]$ in all cases. Indeed clear the
denominators of $\Xi$ and multiply by the indices of
the finitely many chosen orders in their respective rings
of integers. Inverting the fixed embedding matrices gives
coefficients $\le\exp(O(\ell^2))$ for $\xi_i$.
The conjugates of all the prescriptions over the list
are distinct by construction. Moreover different algebraic
values on the entire prime list remain distinct after
reduction at primes $>Z$, since the nonzero norms of their
scaled differences are at most $\exp(O(\ell^2))$.

The conjugate of $\tau_i$ belonging to one of the first $J$
primes is fixed by its Frobenius, so it reduces to a
generator root at that prime. Evaluation of $\xi_i$ there
followed by division by $a$ gives the required local linear
combination of roots. In particular with $z$ equal to the
local combinations at all primes of $g$ and zero modulo
$m_0$, the character in \eqref{eq:transfer} is exactly
$\e_q(z)$.

\subsect{Total degree at least two}
Take the least prime divisor $p_j$ of $q$ in each $I_j$.
These primes divide $d_0$. Fix
$c=d_0/(p_1\cdots p_b)$ and the ranks of the selected primes.
Condition \eqref{eq:cofactor} holds since all repeated
powers divide $m_0\le\exp(\ell^7)$. The prescribed list
and ranks determine the residue $z_c$ at fixed $c$.
Each $p_j$ has an individual residue $y_j(p_j)$.
The product of the $Q_l$ belonging to each orbit gives
one component $m_i\ge X^{\rho_J}$. On dyadic intervals
meeting the conditions of summation, after ordering the
components, \eqref{eq:sizes} and \eqref{eq:scales} hold
for large $X$. Indeed $m=q/d_0\ge X^{1-\delta_*}$,
$\log H_i\gg_J L$, and the ranges in \eqref{eq:auxranges}
allow for dyadic endpoints.

Here are the separations of the weights needed in
\eqref{eq:weyl}.
\begin{itemize}
\item All assignments of the largest primes, their order,
the first two size tests in \eqref{eq:top}, and the
comparison of $Q_J$ with the primes of $c$ can be read
from the components at fixed $c$. The $p_j$ lie below
$Q_J$. We can impose the exact generator roots at the
$Q_l$ and the required lists of fixed roots in the
joint weight on $(\bm,\boldsymbol\zeta)$.
\item The ranks and minimality of the auxiliary primes
are individual restrictions against the primes of $c$,
since the ranges $I_j$ are disjoint. The initial conditions,
$R$ and $w(q)$ are known from $c$, the list and the number
of primes outside $c$. Separate $q\sim X$ and
$c\prod p_j\le X^{\delta_*}$ by the integral of
Section~\ref{sec:weyl}.
\item Fix the classes of $m$ and the auxiliary primes
modulo $m_0$, determined as a modulus by $c$. This fixes
the argument of $\psi$ at cost $\exp(O_J(\ell^7))$.
\end{itemize}
The ranks and dyadic subdivisions cost $L^{O_J(1)}$.
The sampling weight is bounded by a fixed power of $L$.
Each nonempty dyadic block has $M\prod_j P_j\le2X/c$.
Thus \eqref{eq:weyl} bounds this contribution, with all
losses, by
\[
           \ll_J \sum_{c\le X^{\delta_*}}
                     (X/c)L^{O_J(1)}
                     \exp\big(O_J(\ell^7)-c_1 U\big).
\]
This gives \eqref{eq:transfer} for fixed $J$.

\subsect{One rational value at the largest primes}
If the total degree is one, all the $Q_i$ carry the same
rational value $\nu/a$ with $|\nu|\le\exp(O(\ell^2))$.
Since $\bh\notin\cL$, some $p\mid d_0/m_0$ must carry a
different value. Thus $p>Z$, $p\Vert d_0$, $p\nmid a$
and $p\nmid(a z-\nu)$ by the preceding norm bound.

Remove $Q_1,Q_2$, fixing $d'=q/(Q_1Q_2)$.
The remaining ranks, $d_0$ and a witness $p$ are known.
On dyadic intervals $Q_i\sim B_i$, $i=1,2$, we can
separate the order and product conditions and the
sampling weight at cost $L^{O(1)}$. The prescribed fixed
root sets at the first two primes are individual restrictions.
Writing $z_0=z\bmod d_0$, we have
\[
      \e_q(z)=\e\left(\frac{\nu}{a q}\right)
            \e_{a d_0}\left((a z_0-\nu)
                  \,\ov{d'/d_0}\ \ov{Q_1}\ \ov{Q_2}\right)
\]
by division as in \eqref{eq:offset}. In fact $a z-\nu$ is
divisible by $Q_1\cdots Q_J$, and its residue modulo $a d_0$
is determined by $z_0$ even if $(a,d_0)>1$.
Drop the real factor
at cost $X^{-1}\exp(O(\ell^2))$ per term.
Put $b_0=a d_0/p$. For fixed classes of $Q_i\bmod b_0$
the component modulo $b_0$ and the argument of $\psi$ are
fixed. The remaining phase is
$\e_p(\lambda'\ov{Q_1}\ov{Q_2})$ with $\lambda'\ne0\bmod p$.

For each class modulo $b_0$ the vector of sums of unit-bounded
weights in the inverse classes modulo $p$ has Euclidean norm
$O(B_i/(b_0\sqrt p))$. Indeed each entry is $O(B_i/(b_0p))$
by the Chinese remainder theorem and
$b_0p=a d_0\le a X^{\delta_*}=o(B_i)$ from \eqref{eq:top}.
The Fourier matrix of the last phase has norm $\sqrt p$.
Summing over the $b_0^2$ pairs of classes gives
$O(B_1B_2/\sqrt p)$. Since $B_1B_2\ll X/d'$, summing over
$d'$ and allowing $L^{O(1)}$ for weights and subdivisions
costs $\ll_J X L^{O(1)}Z^{-1/2}$ in all. This proves
\eqref{eq:transfer} in the last case.

\subsect{Coupling by finite Fourier inversion}
The conditional Haar model keeps the Fourier coefficient
at every frequency in $\cL$ and gives zero otherwise.
Add independent noise in each coordinate of each law
with Fej\'er density
\[
      K_N(x)=\frac1N\left|\sum_{j=0}^{N-1}\e(jx)\right|^2,
                    \qquad N=\lfloor\exp(20\ell^2)\rfloor .
\]
First restrict both laws to $\cG_{J,X}$, without
renormalizing. For a fixed list and frequency, the sum
of the absolute coefficient differences over all pairs
$(m_0,g\bmod m_0)$ is bounded by the right side of
\eqref{eq:transfer} divided by $W_X$. Indeed choose $\psi$
to rotate each of those differences to the positive real
axis. There is no cost for the number of small pairs.

There are $\exp(O(\ell))$ lists and at most
$(2N+1)^{O(\ell)}=\exp(O(\ell^3))$ frequencies per list
after adding the noise. Finite Fourier inversion and
\eqref{eq:mass} show that the total variation distance
between the two restricted noisy laws, including the type,
tends to zero for fixed $J$. By \eqref{eq:trim} the full
noisy laws have distance tending to zero. These full
laws do not depend on $J$.

The marginal laws of the type agree. Couple the full noisy
observations by maximal agreement within each type, then
draw the original data of each law conditionally on its
own noisy observation and type. Each marginal is unchanged.
By $K_N(x)\ll1/(N\|x\|_{\T}^2)$, with probability tending
to one every noise is within $\exp(-3\ell^2)$ of zero.
This proves \eqref{eq:coupled} and Proposition~\ref{prop:transfer}.

\par\Needspace{7\baselineskip}\section{Interpolation in a product of orders}\label{sec:interpolation}

We prove Theorem~\ref{th:weyl}, dropping the product interval
by separation. From now on $q$ will denote a divisor of a
determinant, introduced in \eqref{eq:regmod}. The original
modulus in \eqref{eq:weyl} is $mcP$.

\subsect{One free integer}
For each $(m_i,\zeta_i)$ choose a nonzero element
\begin{equation}\label{eq:lattice}
             t_i-\sum_{l=1}^{d_i-1}u_{il}\tau_i^l
                                \quad\text{in }\ker\pi_i
\end{equation}
with integral coefficients of absolute value $\ll H_i$.
Such an element exists by the pigeonhole principle, since
the kernel has index $m_i\le 2H_i^{d_i}$. For a linear
component take $t_i=m_i$. The principal ideal it generates
in the order is contained in the kernel. Its index is the
absolute norm, by the determinant of multiplication.
Thus its signed norm is $g_i m_i$ with $0<|g_i|\ll1$.
For prime moduli the same choice of a small element of
norm a bounded multiple of the modulus appears in Entin
and ChatGPT 6.3 Astra \cite[\S4.1, (4.1)]{EA}. For composite
moduli we will keep lists of possible generator roots.
Fix the $g_i$ and put $g=\prod_i g_i$.

Set $t=t_1$, $\alpha_i=t-t_i$, so $\alpha_1=0$. Group the embeddings
by components in sets $I_i$ of sizes $d_i$ and use a subscript
$\nu$ for images under individual embeddings. Thus
\[
  b_\nu=\alpha_i+\sum_{l=1}^{d_i-1}u_{il}\tau_\nu^l
      \quad(\nu\in I_i),\qquad A_i(B)=\prod_{\nu\in I_i}(B-b_\nu),
                 \quad A(B)=\prod_i A_i(B).
\]
Here $B$ denotes an indeterminate. In particular
\begin{equation}\label{eq:norms}
        A_i(t)=g_i m_i,\qquad A(t)=g m,\qquad
          |A_i(t)|\asymp H_i^{d_i},\quad\Omega(|A_i(t)|)\ll\ell .
\end{equation}
Write $\bu$ for all parameters $\alpha_i,u_{il}$ except $\alpha_1$.
We work in the integer box
\begin{equation}\label{eq:box}
       |t|\le H\asymp H_1,\qquad |\alpha_i|,|u_{il}|\ll H_i,\qquad
               \cB=M/H_1,
\end{equation}
where $\cB$ is a bound up to constants for the number of
choices of $\bu$. With $\bu,t$ fixed we know all $m_i$.
There are at most $L^{O(1)}$ choices of $\boldsymbol\zeta$
by the bound on $\Omega$. Separate these in a fixed order
before choosing the primes, so that each box point represents
at most one choice per list. In particular any restrictions
from choosing \eqref{eq:lattice} and all remaining weights
on $(\bm,\boldsymbol\zeta)$ are weights on $\bu,t$ alone.

\subsect{The interpolation determinant}
Use the product $\cO=\prod_i\Z[\tau_i]$ in the power bases of
its components. Let $\mathfrak b\in\cO$ have the images
$b_\nu$ above, and let $\boldsymbol\xi=(\xi_i)_i$ have images
$\xi_\nu$. Define
\begin{align}
  Q&=\det(1,\mathfrak b,\dots,\mathfrak b^{n-1}),&
  w&=\det(1,\mathfrak b,\dots,\mathfrak b^{n-2},\boldsymbol\xi),
                 \label{eq:det}\\
  Q\Delta_0&=\prod_{\nu<\mu}(b_\mu-b_\nu),&
  \Delta_0&=\prod_i\prod_{\substack{\nu<\mu\\\nu,\mu\in I_i}}
                                     (\tau_\mu-\tau_\nu).
                 \label{eq:vand}
\end{align}
Use the ordering by components in both determinants.
The second identity follows by applying the embeddings to
the first determinant. The nonzero factor $\Delta_0$ involves
only pairs \emph{within} components. In particular copies of
the same field cause no difficulty.

For $Q\ne0$, Cramer's rule gives an integral polynomial $W$
of degree at most $n-1$ with
\begin{equation}\label{eq:cramer}
        W(\mathfrak b)=Q\boldsymbol\xi,\qquad
            [B^{n-1}]W=w,\qquad W(t)\equiv aQ z\bmod m .
\end{equation}
For the congruence, evaluate in each component by $\pi_i$,
using \eqref{eq:lattice}. The entries of $\bu$ alone
determine $A,Q,W$.

\subsect{The regular part of the determinant}
Let $C_6$ be a fixed integer divisible by $a$, by all possible
$|g|$ and by $|\Nm_{K/\Q}\Delta_0|$. Put
\begin{equation}\label{eq:regmod}
 Q_{\rm bad}=\prod_{\substack{p^e\Vert Q\\p\mid C_6 c w A(t)}}p^e,
 \qquad q=|Q|/Q_{\rm bad},\qquad c_3=1/(8n_*).
\end{equation}

\begin{lem}\label{lem:box}
Outside $O(M\exp(-c_2 U))$ points of \eqref{eq:box}, for
some fixed $c_2>0$, we have
\begin{equation}\label{eq:regular}
 \begin{gathered}
    X^{c_3}\le |Q|\le X^{O(1)},\qquad
                  |b_\nu-b_\mu|\ge1\quad(\nu\ne\mu),\\
    Q_{\rm bad}\le\exp(O(U)),\qquad
         \prod_{\substack{p^e\Vert Q\\ e>J_*}} p^e\le\exp(O(U)).
 \end{gathered}
\end{equation}
The absolute values in the first line use a fixed complex
embedding of $K$. All estimates are uniform in the allowed
prescriptions $\xi_i$ and $c$.
\end{lem}

We prove this lemma in Section~\ref{sec:divisors}. Its
exceptions contribute an admissible error to \eqref{eq:weyl}
even with the multiplicity $L^{O(1)}$. Henceforth
$q\ge X^{c_3/2}$ and $(q,agw mc)=1$ on our support.
For fixed $\bu$, separate the possible values of $Q_{\rm bad}$
at cost $\exp(O(U))$ by including the choice in the weight on
$t$. Factor $c=c_{\rm s}c_{\rm r}$ by putting into
$c_{\rm s}$ the exact prime powers of $c$ with exponent
at least two or with prime dividing $C_6 Q$. Thus
\begin{equation}\label{eq:remain}
    c_{\rm s}\le\exp(O(U)),\qquad C_* =a Q c_{\rm s}/q,\qquad
                 |C_*|\le\exp(O(U)).
\end{equation}
Indeed use \eqref{eq:cofactor} for the repeated powers
and $C_6 Q_{\rm bad}$ for the other primes included.
The factors of $c$ are known from $\bu$ and $c$ alone.
For the given choice of $Q_{\rm bad}$, the quantities
$q,C_*$ are also independent of $t$.

\subsect{A repeated value}
The following identity uses the interpolation argument of
Hu \cite[Lemma~3.1, (3.4)]{Hu}. We give the argument
for our product of orders. Define
\begin{equation}\label{eq:coinc}
    s\equiv ([B^{n-2}]W)/w-[B^{n-1}]A\bmod q .
\end{equation}
Then
\begin{equation}\label{eq:identity}
                  (B-s)W(B)\equiv w A(B)\pmod q .
\end{equation}
Indeed the difference has degree at most $n-2$ modulo $q$
and vanishes at $\mathfrak b$ in $\cO/q\cO$. The vectors
$1,\mathfrak b,\dots,\mathfrak b^{n-2}$ extend to a basis
with $\boldsymbol\xi$ since their determinant $w$ is a
unit. This proves the polynomial identity, including at
prime powers.

At every $p\mid q$, reduce in the residue field of a prime
$\mathfrak p$ of $K$ over $p$. There are exactly $n-1$
distinct $b_\nu$ there. Indeed \eqref{eq:vand} forces a
repetition, and the first $n-1$ columns of the Vandermonde
are independent by $p\nmid w$ and the invertibility of the
change of bases. Every $b_\nu$ is a zero of $W$ by
\eqref{eq:cramer}, and $W$ has degree $n-1$ modulo $p$.
Comparing zeros in \eqref{eq:identity} gives
\begin{equation}\label{eq:pair}
           s\equiv b_\nu\equiv b_\mu\pmod{\mathfrak p}
                             \quad\text{for some }\nu\ne\mu .
\end{equation}
This property will enter the counting argument in
Section~\ref{sec:energies}.

\subsect{The local and common parts of the phase}
Discard the primes $p_j\mid Q$, costing a relative
$O(\sum_j L/P_j)$ per box point, negligible by
\eqref{eq:scales}. Then $P$, $|C_*|$, $c_{\rm r}$ and $q$ are pairwise
coprime. The integer $l=(aQ z-W(t))/m$ gives
\begin{equation}\label{eq:splitphase}
         \frac z{mcP}=\frac{W(t)}{aQmcP}+\frac l{C_*q c_{\rm r} P}.
\end{equation}
For $\nu\in I_i$ we have $|t-b_\nu|\asymp H_i$ since
each factor is $O(H_i)$ and their product has size
$\asymp H_i^{d_i}$. Lagrange interpolation gives
\[
    \left|\frac{W(t)}{Qm}\right|=
    \left|\sum_\nu\frac{g\xi_\nu}
                  {(t-b_\nu)\prod_{\mu\ne\nu}(b_\nu-b_\mu)}\right|
                           \ll \exp(C_4\ell^2)/H_1 .
\]
Thus we can drop the first term of \eqref{eq:splitphase}.
For the second, use the Chinese remainder theorem with the
sign of $C_*$ included.
\begin{itemize}
\item Modulo $q$, \eqref{eq:identity} gives $(t-s,q)=1$
and the factor
\begin{equation}\label{eq:commonphase}
                \e_q\left(\frac{\lambda}{(t-s)P}\right),
                          \qquad \lambda=-g w/(C_* c_{\rm r})\bmod q .
\end{equation}
Indeed $l\equiv-W(t)/m\bmod q$ and $A(t)=gm$.
\item Modulo $|C_*|$, $l$ is known from $z\bmod mc$ since
changing $z$ by $mc$ changes $l$ by $aQc$. Thus after
fixing the class of each $p_j\bmod |C_*|$ this factor is
a weight in $t$ alone. No inverse of $m$ modulo $|C_*|$
is needed.
\item Modulo $c_{\rm r}$ we keep the extra phase
\begin{equation}\label{eq:extra}
        \e_{c_{\rm r}}\left(
           \frac{g(a Q z_c-W(t))}{a Q c_{\rm s} A(t) P}\right).
\end{equation}
This uses $(a Q g m,c_{\rm r})=1$ and $z\equiv z_c\bmod c$.
If $c_{\rm r}=1$ this factor is one. The numerator after
inverting the constant $aQ c_{\rm s}$ is a polynomial
of degree less than $n$ in $t$, and the denominator uses
the norm polynomial $A$ of degree $n$.
\item Modulo $p=p_j$ the factor is
\begin{equation}\label{eq:localphase}
         \e_p\left(\frac{g(aQy_j(p)-W(t))}
                         {aQc A(t)\prod_{\nu\ne j}p_\nu}\right).
\end{equation}
Include the condition $p\nmid A(t)$ by extending this
factor by zero on forbidden inputs.
\end{itemize}
The class restrictions on the primes and the choices of
$Q_{\rm bad}$ cost $\exp(O(U))$ in all. We are left with
\eqref{eq:commonphase} and \eqref{eq:extra}, a weight on
$t$ supported on \eqref{eq:norms} with $(A(t),c_{\rm r})=1$,
and for each prime a function of that
prime and the residues of all other variables modulo it.
Our aim is a saving $\exp(-c_4 T)$ before the cost just
mentioned, averaged over $\bu$. Here $U=o(T)$.

\par\Needspace{7\baselineskip}\section{Large powers and common divisors}\label{sec:divisors}

We prove Lemma~\ref{lem:box}. Replace the coordinates
$\bu,t$ by those of
\[
              z_\nu=b_\nu-t
                     =\alpha_i-t+\sum_{l=1}^{d_i-1}u_{il}\tau_\nu^l
                              \qquad(\nu\in I_i)
\]
in the power bases of the components. This integral change
is injective since $\alpha_1=0$. Enlarge the domain to a box
of sides $O(H_i)$ for all $d_i$ coordinates of component
$i$, of volume $O(M)$. In this section proportions refer
to division by $M$.

\subsect{Sizes}
For each pair $\nu\ne\mu$, write $H_*$ for the larger of
the two component scales. The difference $z_\nu-z_\mu$
has a fixed nonzero coefficient in a variable of scale
$H_*$. Take the constant coordinate of a larger component
for different groups and the coefficient of degree one
for two embeddings of the same group. Fixing the other
variables, the proportion for which
$|z_\nu-z_\mu|<H_*^{1/2}$ is $O(H_*^{-1/2})$, by intersecting
a complex disk with a line. Each cost is
$\ll\exp(-c_2 U)$ by \eqref{eq:scales}. Some pair meets a
group with $H_i\ge X^{1/(2n_*)}$ by \eqref{eq:sizes}.
Equation~\eqref{eq:vand} now gives the first line of
\eqref{eq:regular}.

\subsect{Large prime powers}
Fix a pair as above. The nonzero integer
\[
                     D_*=\Nm_{K/\Q}(z_\nu-z_\mu)
\]
has size $O(H_*^D)$ and is a polynomial in the selected
variable of degree $D$ with fixed nonzero integral leading
coefficient $A_*$. For $p^l\mid D_*$ its integer inputs
lie in at most $D$ classes modulo
\begin{equation}\label{eq:padic}
                p^{\max(0,\lceil(l-v_p(A_*))/D\rceil)}.
\end{equation}
Indeed, factor the polynomial over an algebraic closure of
$\Q_p$. For at least one root the difference between the
input and that root has valuation at least
$(l-v_p(A_*))/D$. Any two inputs giving that root agree
to the indicated precision.

If $p>e^U$ and $p^{8D}\mid D_*$, then $p\ll H_*^{1/8}$.
Summing the bound $O(p^{-2}+H_*^{-1})$ from
\eqref{eq:padic} gives $O(\exp(-c_2 U))$ after decreasing
$c_2$. For the remaining primes, suppose the part of $|D_*|$
with exponents $l\ge8D$ exceeds $e^{4D U}$. Then the
product of the $p^{\lfloor l/(2D)\rfloor}$ over these primes
exceeds $e^U$, and each prime is $\le e^U$. By multiplying
one prime at a time we find $e^U<h\le e^{2U}$ such that
$h^{2D}\mid D_*$. By \eqref{eq:padic} and the Chinese
remainder theorem this costs at most
\[
        \ll\sum_{e^U<h\le e^{2U}}D^{\omega(h)}
                         (h^{-2}+H_*^{-1})\ll \exp(-c_2 U).
\]
Primes dividing $A_*$ cost a fixed factor in the modulus
of the classes. The last bound uses $D^{\omega(h)}=h^{o(1)}$
and $\log H_*/U\to\infty$.

Taking norms in \eqref{eq:vand} gives the identity
\[
       D v_p(Q)+v_p(\Nm_{K/\Q}\Delta_0)
               =\sum_{\nu<\mu}v_p(\Nm_{K/\Q}(z_\nu-z_\mu)).
\]
When $v_p(Q)>J_*$, the terms of size less than $8D$ on
the right contribute at most $D v_p(Q)/2$ by the choice
of $J_*$. The preceding bounds for the pairs therefore give
the last product bound in \eqref{eq:regular}.

\subsect{Primes common to two polynomials}
It remains to bound the radical of $(Q,C_6 c w A(t))$.
The integer $c$ is fixed, possibly as large as $X^{\delta_*}$.
We will add its primes to a short list of candidates.
The polynomials $Q,w$ are unchanged by translating every
$b_\nu$ by $-t$, by column operations in \eqref{eq:det}.
Moreover $A(t)=\prod_\nu(-z_\nu)$ in the new coordinates.

The two polynomials $Q$ and $w A(t)$ are coprime. To see
this, extend scalars to $K$ so the individual $z_\nu$ are
independent coordinates. The factors of $Q$ are the
differences $z_\mu-z_\nu$ up to constants. On setting
$z_\mu=z_\nu$, subtract the corresponding rows in the
determinant for $w$ in embedding coordinates. One obtains
up to sign $\xi_\mu-\xi_\nu$ times the Vandermonde on the
other $n-1$ rows. This is a nonzero polynomial by the
distinctness hypothesis. No difference divides $A(t)$
either.

Return to the integer power coordinates $x_i$, now indexing
the $n$ coordinates separately, of scales $H'_i$.
Choose a fixed integral direction $v$ on which the leading
homogeneous part of $Q$ is nonzero. Use as free variable
$x_j$ with $H'=H'_j$ smallest among those with $v_j\ne0$.
Replace the others by $v_jx_i-v_i x_j$. This is an injective
change with new coordinates of size $O(H'_i)$. Clearing
fixed denominators makes the leading coefficient of $Q$
in $x_j$ a nonzero fixed integer. The resultant of the two
polynomials in $x_j$ is a nonzero polynomial in the remaining
coordinates, of bounded degree with coefficients $\exp(O(\ell^2))$.
Its zero set contributes $O(1/H_1)$ in proportion, by
induction on the number of variables using the univariate
root bound.

For fixed remaining coordinates off that set, every common
prime outside a fixed finite set divides either the resultant
value or $c$. The resultant value times $c$ is a nonzero
integer of size $X^{O(1)}$, so there are $O(L)$ candidate
primes. Those exceeding $e^U$ cost in all
$O(L(e^{-U}+1/H'))$ by counting zeros of $Q$ modulo each
prime. If the product of common smaller primes outside the
fixed set exceeds $e^U$, extract a squarefree divisor in
$(e^U,e^{2U}]$. It has at most $(2+o(1))U/\log U$ factors,
by the factorial lower bound for a product of distinct primes.
Among the $O(L)$ candidates the number of possible divisors
is thus at most
\[
   \exp\left(\left(\frac{8(b+1)\theta}{1-4(b+1)\theta}
                         +o(1)\right)U\right)\le e^{2U/3}.
\]
Indeed use $\binom{m}{j}\le(em/j)^j$ and
$20(b+1)\theta<1$. For each divisor the zeros of $Q$ lie in
$\exp(o(U))$ classes by the bound on its degree at each prime.
Their combined cost is $O(\exp(-c_2 U))$. This bounds the
radical by $\exp(O(U))$ off the exceptional set. Raising it
to the fixed power $J_*$ and including the large powers proves
the bound for $Q_{\rm bad}$, and finishes Lemma~\ref{lem:box}.

\par\Needspace{7\baselineskip}\section{Exchanging a prime for a difference}\label{sec:progressions}

We use repeated differencing as in Hu \cite[Sections~5--7]{Hu}.
Here the primes can be as small as $\exp(L^{1-\delta})$
with fixed $\delta>0$. We will keep a progression for each
new variable. After each exchange we average over the lifts
of one residue class and keep the class fixed inside each
sum. This preserves the normalization even for short primes.

\subsect{The sum at one stage}
Fix $\bu$ and the regular data of Section~\ref{sec:interpolation}.
After $i-1$ exchanges, $1\le i\le b+1$, there are $i$
integer variables in $[-H,H]$, each on a specified progression.
Denote the last by $x$ and the earlier ones by $\by$.
Write the class of $x$ as $r\bmod A_0$ with $0\le r<A_0$,
initially $A_0=1$, and normalize its length by
\[
                       N=\lceil 2H/A_0\rceil+2 .
\]
Use the corresponding normalization for every earlier
variable. The remaining primes $p_i,\dots,p_b$ are
normalized by $P_i,\dots,P_b$. The part of the phase from \eqref{eq:commonphase} has the form
\begin{equation}\label{eq:phasei}
     \e_q\left(\frac{\lambda_i}
      {(x-s)\prod_{y\in\by}(y-s)\prod_{\nu=i}^b p_\nu}\right),
                          \qquad\lambda_1=\lambda .
\end{equation}
In addition we have a phase of the form
\begin{equation}\label{eq:extrai}
     \e_{c_{\rm r}}\left(\frac{B_i(\by,x)}
           {A(x)\prod_{y\in\by} A(y)\prod_{\nu=i}^b p_\nu}\right)
\end{equation}
where $B_i$ is a polynomial over $\Z/c_{\rm r}\Z$ of
degree less than $n$ in each variable. This holds initially
by \eqref{eq:extra}. We omit this phase if $c_{\rm r}=1$.
All integer variables carry individual weights of absolute
value at most one, supported on the size and $\Omega$
conditions of \eqref{eq:norms} and the invertibility of
their differences from $s$ modulo $q$. We require also
that each $A(x)$ be a unit modulo $c_{\rm r}$. Each remaining prime
carries a function of absolute value at most one of that
prime and the residues of all other variables, including
the other primes, modulo that prime. We may extend each such
function by zero. Keep only remaining primes coprime
to $q c_{\rm r} A_0$. With $\lambda_i$ and the progressions
fixed, let $S_i$ be the supremum of the absolute sum
over these weights and all such polynomial numerators $B_i$,
divided by the product of the normalizing lengths for all
variables. We may increase the prime
normalizations by a fixed factor to bound all normalized
masses by one. This costs bounded factors below.

\subsect{Removing one prime weight}
Take $i\le b$, $x=r+A_0 l$ and $p=p_i$.
Apply Cauchy--Schwarz over the earlier variables, the other
primes, $p$ and $l\bmod p$. The local function at $p$ is
constant in each inner sum and drops out. More explicitly,
for each choice of the earlier variables and later primes,
let $V_p(l)$ be the product at $l$ of all factors except
the local function at $p$. This includes \eqref{eq:phasei},
\eqref{eq:extrai} and the functions at the later primes.
Then $S_i^2$ is bounded,
up to a constant and taking the supremum over the weights, by
the normalized sum over the earlier variables and later
primes of
\begin{equation}\label{eq:classsq}
      \frac1{N^2}\sum_{\substack{p\sim P_i\\p\ {\rm prime}\\
                                      (p,q c_{\rm r} A_0)=1}}
          \sum_{\gamma\bmod p}
                    \left|\sum_{l\equiv\gamma\bmod p}V_p(l)\right|^2 .
\end{equation}
Indeed there are $O(P_i^2)$ pairs of prime and class, which
cancels the square of the prime normalization.
In an expanded square put $y'=r+A_0 l'$ and $l-l'=pj$.
The first phase on the pair is
\begin{equation}\label{eq:pairphase}
    \e_q\left(\frac{-\lambda_i A_0 j}
     {(x-s)(y'-s)\prod_{y\in\by}(y-s)\prod_{\nu>i}p_\nu}\right).
\end{equation}
The second phase has the form \eqref{eq:extrai} for
$i+1$, with the old variables $\by$ suppressed in the formula
\begin{equation}\label{eq:bezoutian}
 B_{i+1}(x,y')=A_0 j
           \frac{B_i(x)A(y')-B_i(y')A(x)}{x-y'} .
\end{equation}
Here $x-y'=A_0 p j$. The division in \eqref{eq:bezoutian}
is polynomial division by a monic linear polynomial.
Every term from a pair of monomials of degrees at most
$n$ has degree at most $n-1$ in each of $x,y'$ after
division. The degrees in the old variables are unchanged.
Earlier weights become squared absolute values. The last
weight and its conjugate are individual weights on $x,y'$.
Each later prime function is multiplied by its conjugate
with $x$ replaced by $y'$.

\subsect{Extending to every integer}
We can add the expanded terms for all other integers
$h\sim P_i$ in place of $p$, with $j=(l-l')/h$ and the
phases \eqref{eq:pairphase} and \eqref{eq:bezoutian}.
For this step it is important that $(h,q c_{\rm r})$ need
not be one. At fixed $h$ and in each
class modulo $h$, the new phase on pairs is the quotient
of two unit phases on individual entries. In fact for
$x''=r+A_0 l''$ the identity
\[
      \frac{l-l''}{h}(y'-s)-\frac{l'-l''}{h}(x-s)
                         =\frac{l-l'}{h}(x''-s)
\]
holds over the integers in the class. Dividing by the three
unit factors modulo $q$ proves the quotient assertion by
fixing one reference $l''$ in the support.

For the second phase, lift $A,B_i$ to integral polynomials.
In a fixed class, the numerator in
\eqref{eq:bezoutian} including its prefactor is
$(B_i(x)A(y')-B_i(y')A(x))/h$, an integer even if $h$
is a nonunit. Its cyclic sum over the pairs on three
points, each time multiplied by $A$ at the third point,
is zero by cancellation before dividing by $h$.
Reduce modulo $c_{\rm r}$ and divide by the three units.
This proves the same quotient property for the second
phase. All other factors are still the products of
individual weights and their
conjugates, with $h$ substituted in the later prime functions.
Consequently each added class contributes a nonnegative
square. The diagonal $l=l'$ now costs $O(P_i/N)$.

\subsect{Restrictions on the differences}
For each nonzero $j$ there are $O(NP_i)$ choices of $h,l,l'$
and $|j|\ll N/P_i$. We retain
\begin{equation}\label{eq:kept}
     (N/P_i)e^{-T}\le |j|\ll N/P_i,\qquad
          (j,Q)\le e^T,\qquad p_\nu\nmid j\quad(\nu>i).
\end{equation}
The small $j$ cost $O(e^{-T})$. To justify the gcd
restriction use
\[
  \frac1J\sum_{1\le j\le J}(j,Q)^{1/2}
      \le \sum_{d\mid Q}d^{-1/2}
      \le\prod_{p\mid Q}(1-p^{-1/2})^{-1}
      \le\exp(O(\sqrt L)).
\]
There are $O(L)$ prime divisors and the $l$th one is at
least $l+1$. Thus the cost is $\ll e^{-T/3}$.
For fixed $j$, the last restrictions cost
$O(\sum_{\nu>i}L/P_\nu)$ in the normalized outer variables,
since $j$ has $O(L)$ prime factors. These restrictions ensure
that $A_0|j|$ is invertible modulo all the later primes
and can be left in their prime weights.

\subsect{The new classes}
For fixed $j$, take $l\equiv l'\bmod |j|$ and set
$h=(l-l')/j$. Every later prime $p_\nu$ can recover
$h\bmod p_\nu$ from $x,y'\bmod p_\nu$ by division by
$A_0 j$. The restriction $h\sim P_i$ is an interval
condition on $l-l'$. Intersect this interval with the range
of possible differences and expand on a cyclic group of
length $4N+1$. The sum of the absolute Fourier coefficients
is $O(\log(2N))$ by the geometric series bound. The two
separated phases can be absorbed in the individual weights.
Thus $x,y'$ now range over the same class $r'\bmod A_1$,
where $A_1=A_0|j|$ and $r'$ lifts $r$. Keep $x$ among
the earlier variables and use $y'$ as the last variable.
The new numerator is $\lambda_{i+1}=-\lambda_i A_0 j$.
Every remaining weight has the required form.

The new normalization satisfies
\[
        N'=\lceil 2H/A_1\rceil+2\asymp N/|j|,\qquad
                             P_i\ll N'\ll P_i e^T.
\]
It follows inductively that $P_i/N\ll e^{-c_5 T}$ at every
exchange, by \eqref{eq:scales}, starting with $N\asymp H_1$.
For $j$ fixed the normalizing factor is
$|j|(N')^2/N^2\ll 1/|j|$ when taking the average over lifts.
Together these estimates yield
\begin{equation}\label{eq:recur}
      S_i^2\ll e^{-c_5 T}+
            L\sum_j\frac1{|j|}\,
                        \E_{r'\mapsto r} S_{i+1}(j,r').
\end{equation}
The sum uses the size and gcd restrictions in
\eqref{eq:kept}. The average is uniform over all $|j|$ lifts.

\subsect{What remains after the exchanges}
The sum of the positive weights $1/|j|$ is $O(L)$ at
each step. By repeated Cauchy--Schwarz, for a fixed $C_7$,
\begin{equation}\label{eq:iterated}
     S_1^{2^b}\ll L^{C_7}
         \left(e^{-c_5T}+
         \sum_{j_1,\ldots,j_b}\frac{\E_{\rm cl} S_{b+1}}
                                      {|j_1\cdots j_b|}\right).
\end{equation}
The expectation is over the successive uniform lifts. For
a fixed chain $j_1,\ldots,j_b$, the steps are
$a_i=\prod_{l\le i}|j_l|$. There is one final variable for
each $a_i$, and an extra one with step $a_b$. Each of their
classes, taken individually, is uniform modulo its step.
The two classes at the last step are identical. We use only
the individual uniformities. The size restrictions on the
chain depend on the scales and preceding differences. The
gcd restrictions also involve $Q$, but are independent of
the classes.

All the $a_i$ satisfy $(a_i,Q)\le\exp(bT)$ and
$(\lambda_{b+1},q)\le\exp(O_b(T))$ by the recursion and
$(\lambda,q)=1$. Reduce the last phase to
\begin{equation}\label{eq:lastq}
              q'=q/(\lambda_{b+1},q)\ge X^{c_3/3}.
\end{equation}
The first numerator is now a unit modulo $q'$. The property \eqref{eq:pair}
holds for every prime of $q'$. The phase from
\eqref{eq:extrai} uses a multilinear form on the vectors
\begin{equation}\label{eq:vec}
                V(x)=\frac{(1,x,\ldots,x^{n-1})}{A(x)}
                               \bmod c_{\rm r},
\end{equation}
one per integer variable. Indeed expand $B_{b+1}$ in
monomials using the degree bound in each variable.
Every terminal normalizing
length $N$ satisfies
\begin{equation}\label{eq:short}
                \tfrac12 L^{1-\theta}\le\log N=o(L),
\end{equation}
by the ranges of the $P_i$ and \eqref{eq:exps}. We next
prove a counting estimate for precisely these lengths.

\par\Needspace{7\baselineskip}\section{Additive coincidences of short sums of inverses}\label{sec:energies}

We prove the estimate that allows the last progressions in
Section~\ref{sec:progressions} to have subpower length.
We state it for a fixed step, independently of how the step
was obtained. The main point is that the exponent of
non-concentration will be independent of the lower cutoff
for divisors.

Use the parameter box for $\bu$ in \eqref{eq:box}, with
$Q\ne0$ and the large power bound of \eqref{eq:regular}.
Let $q'\mid Q$ be positive, with a residue $s\bmod q'$
satisfying \eqref{eq:pair} at each of its prime divisors.
For an integer $a_0\ge1$ fix a class $0\le r<a_0$ and take
any subset of the integers
\begin{equation}\label{eq:support}
 \begin{gathered}
     |x|\le H,\qquad x\equiv r\bmod a_0,\qquad (x-s,q')=1,\\
      |A_i(x)|\asymp H_i^{d_i},\qquad \Omega(|A_i(x)|)\ll\ell
                                    \quad\text{for all }i.
 \end{gathered}
\end{equation}
All implied constants are fixed. Set $N=\lceil2H/a_0\rceil+2$
and give mass $1/N$ to the inverse of $x-s$ in $\Z/q'\Z$
for each chosen $x$, adding masses if necessary. Denote the
resulting positive measure by $\mu$, of mass at most one.
Write $*$ for additive convolution.

\begin{prop}\label{prop:energy}
For $\theta$ sufficiently small in terms of $D,n_*$ there
are constants $\gamma>0$ and $C_8\ge1$ depending only on
$D,n_*$ with the following property. Fix $\eps>0$.
Take a fixed step $a_0$ with $N$ satisfying \eqref{eq:short},
and require $(a_0,Q)\le\exp(o(L))$. Apart from
$O(\cB a_0 X^{-c_6})$ pairs $(\bu,r)$ for some $c_6>0$,
we have, with $k_0=\lceil C_8 L/\log N\rceil$,
\begin{equation}\label{eq:nc}
       \max_{z\bmod v}\,
       \sum_{\substack{y\bmod q'\\ y\equiv z\bmod v}}\mu^{*k_0}(y)
                      \le v^{-\gamma}
                      \qquad(v\mid q',\ v\ge X^\eps).
\end{equation}
This holds simultaneously for all the indicated $q',s$ and
subsets. The exponent $c_6$ may depend on $\eps$. The
$o(L)$ bounds can be any given uniform bounds of that order.
\end{prop}

\begin{proof}
Use $\beta,\eta,\gamma$ from \eqref{eq:constants} and
take $0<\theta\le\eta/100$.
Take a dyadic range $V\le v<2V$, $V\ge X^\eps/2$.
Since $|Q|\le X^{O(1)}$ with exponent bounded in terms of
$n_*$, we have $\log V\asymp_\eps L$ for relevant ranges.
Let
\[
                    j=\left\lfloor
                         \frac{\eta\log V}{\log N}\right\rfloor.
\]
We have $j\to\infty$ and $j\ll L^\theta$. For the sum of
squares of the masses of $\mu^{*j}$ reduced modulo $v$,
multiply by $N^{2j}$. What remains is the number of ordered tuples
in the support satisfying
\begin{equation}\label{eq:congru}
        \sum_{\lambda=1}^{2j}\frac{\sigma_\lambda}{x_\lambda-s}
           \equiv0\bmod v,\qquad
           \sigma_\lambda=
           \begin{cases}1&\lambda\le j,\\-1&\lambda>j.\end{cases}
\end{equation}
Write $x_\lambda=r+a_0 t_\lambda$, $|t_\lambda|\le N$.
Define
\begin{equation}\label{eq:G}
 \begin{gathered}
       G(B)=\sum_{\lambda=1}^{2j}\sigma_\lambda
                     \prod_{\kappa\ne\lambda}(t_\kappa-B),
       \qquad G_*(B)=a_0^{2j-1}G(B/a_0),\\
                     z_\nu=b_\nu-r.
 \end{gathered}
\end{equation}
We first treat the tuples for which $G_*(z_\nu)=0$ in $K$
for some $\nu$, including those with $G=0$ identically.

\subsect{Exact relations}
Since all the norms in \eqref{eq:support} are nonzero, the
equality at $z_\nu$, $\nu\in I_i$, is equivalent to
\begin{equation}\label{eq:exact}
               \sum_{\lambda=1}^{2j}
                         \frac{\sigma_\lambda}{x_\lambda-b_\nu}=0 .
\end{equation}
For each fixed progression and $\bu$ the number of such
tuples is at most
\begin{equation}\label{eq:exactcount}
                          N^j\exp(O(j^2\ell)).
\end{equation}
To see this use the full ring of integers of the image of
$K_i$ under $\nu$. For each denominator take its principal
ideal. Its norm is $|A_i(x_\lambda)|$, so it has at most
$C_9\ell$ prime ideal factors with multiplicity. All
conjugates of the denominator have absolute value $O(H_i)$.
Their product in absolute value is $\asymp H_i^{d_i}$,
hence each absolute value is $\asymp H_i$. A given ideal
can therefore arise from only $O(1)$ choices of $x_\lambda$.
The ratio of any two generators is a unit with all
conjugates bounded, from a finite set.

At any prime ideal a positive maximum of the valuations of
the denominators must occur at least twice, by
\eqref{eq:exact}. At each level up to that maximum, assign
one copy of the prime ideal to the subset of positions
whose valuations reach the level. All subsets used have
size at least two. Thus there are integral ideals $I_S$
for the subsets $S\subset\{1,\ldots,2j\}$ with $|S|\ge2$
such that the denominator ideal at position $\lambda$ is
$\prod_{S\ni\lambda}I_S$. Use the unit ideal for an unused
subset.

For position $\lambda$ let $f_\lambda((I_S)_{S\ni\lambda})$
count the allowed $x_\lambda$ with this product ideal,
enlarging the support to the progression and the norm
conditions in \eqref{eq:support}. We have
\[
    \|f_\lambda\|_\infty\ll1,\qquad
          \|f_\lambda\|_1\le N(2^{2j})^{C_9\ell}.
\]
The latter bound assigns each prime ideal factor to a
subset containing $\lambda$. With counting measure,
\[
     \sum_{(I_S)}\prod_\lambda f_\lambda
                             \le\prod_\lambda\|f_\lambda\|_2 .
\]
Indeed sum over one $I_S$ at a time using H\"older with
exponent $|S|$ on its $|S|$ incident functions and bound
the resulting norms by their $\ell^2$ norms in that variable.
Iteration gives the displayed inequality. Every solution
has at least one such decomposition. Using the two norm
bounds proves \eqref{eq:exactcount}, also after summing
over $\nu$. Dividing by $N^{2j}$ costs
$V^{-\eta+o(1)}$, since $\log N=o(L)$ and $j^2\ell=o(L)$.

\subsect{When all the algebraic values are nonzero}
We now fix the integers $(t_\lambda)$ with $G\ne0$ and
count pairs $(\bu,r)$ that allow \eqref{eq:congru} for
\emph{some} permitted $q',s,v$ in the range, with
$G_*(z_\nu)\ne0$ for every $\nu$. The radical of $v$ is
$\ge V^{1/J_*-o(1)}$ by \eqref{eq:regular}. Remove the
primes dividing $a_0$, costing a product $\le X^{o(1)}$
by $(a_0,Q)\le\exp(o(L))$. Remove also the primes dividing
every coefficient of $G$. Their product is at most the
absolute value of a nonzero coefficient, hence at most
$2j(2N)^{2j}\le V^{3\eta}$ for large $X$.

For each remaining prime, clearing the denominators in
\eqref{eq:congru} gives $G_*(s-r)=0\bmod p$. Assign the
prime to a pair as in \eqref{eq:pair}. For some fixed
pair $\nu,\mu$ the squarefree product $b_0$ of the assigned
primes satisfies
\begin{equation}\label{eq:witness}
 \begin{gathered}
          V^\beta\le b_0\le 2V,\qquad
          z_\nu\equiv z_\mu,\qquad
          G_*(z_\nu)\equiv G_*(z_\mu)\equiv0\pmod{\mathfrak p}
                       \quad(p\mid b_0),
 \end{gathered}
\end{equation}
with one choice of $\mathfrak p$ over each $p$.
We may sum over the bounded number of pairs.

Use the integer coordinates of the $z_\nu$ in the respective
power bases. The map replaces $\alpha_i$ by $\alpha_i-r$ and adds the
constant $-r$ in the first component, so is injective.
We may enlarge to the full box with sides $O(H_i)$.
Its volume is $O(\cB H_1)\ll\cB a_0 X^{o(1)}$ by
\eqref{eq:short}. Write $H_*$ for the larger scale in
the selected pair. Since $Q\ne0$, the nonzero integer
$\Nm_{K/\Q}(z_\nu-z_\mu)$ has size $O(H_*^D)$ and is
divisible by $b_0$. Therefore
\begin{equation}\label{eq:largeterm}
                             H_*\ge V^{\beta/(2D)}
\end{equation}
for large $X$. We can count the constant coordinate in a
component of this scale.
\subsect{Two different components}
Let $\nu$ be in a component of scale $H_*$.
Fix all coordinates except its constant coordinate.
The integer
\[
                        B_*=\Nm_{K/\Q}(G_*(z_\mu))
\]
is fixed and nonzero, with $\log |B_*|\ll j L$. It is
divisible by $b_0$. We count only its squarefree divisors
of size $\le2V$. Each has at most
$R_0=\lfloor 2\log V/\ell\rfloor$ prime factors for large
$X$, by the factorial bound and $\log V\asymp_\eps L$.
There are $O(jL)$ candidate primes, so the number of these
divisors is bounded by
\[
        \sum_{h\le R_0}\binom{\lceil C_{10} j L\rceil}{h}
           \le (C_{11} j L/R_0)^{R_0}
           \le V^{2\theta+o(1)} .
\]
Here and below the $o(1)$ may depend on $\eps$. For each
$b_0$ there are at most $D^{\omega(b_0)}=V^{o(1)}$
choices of prime ideals above its primes. The congruence
$z_\nu\equiv z_\mu$ determines at most one class of the
constant coordinate modulo each $p$, even in a larger
residue field. By \eqref{eq:largeterm} the proportion of
possible choices of that coordinate is at most
\begin{equation}\label{eq:coord}
     \ll V^{2\theta+o(1)}(V^{-\beta}+1/H_*)
                       \ll V^{2\theta-\beta/(2D)+o(1)} .
\end{equation}

\subsect{Two embeddings of the same component}
Now the difference $z_\nu-z_\mu$ is independent of the
constant coordinate. Fix the others. The norm of the
difference is a nonzero integer of size $X^{O(1)}$, with
$X^{o(1)}=V^{o(1)}$ divisors. For each prime dividing a
possible $b_0$, the polynomial $G_*$ is nonzero modulo $p$
by the exclusions above. Thus $G_*(z_\nu)=0$ in the
residue field allows at most $2j$ classes of the constant
coordinate for a given prime ideal, since that coordinate
enters with coefficient one. This gives at most
$(2Dj)^{R_0}\le V^{2\theta+o(1)}$ classes modulo $b_0$.
We obtain \eqref{eq:coord} again.

\subsect{Uniformity over divisors and residues}
Both counts, including the enlargement of the box and all
pairs, give $O(\cB a_0 V^{-20\eta})$ choices of $(\bu,r)$
per fixed tuple of indices. Sum over the $(t_\lambda)$
and divide by $N^{2j}$, at cost $\le3^{2j}=V^{o(1)}$.
By Markov's inequality, outside $O(\cB a_0 V^{-5\eta})$
pairs $(\bu,r)$ the normalized count of the union over
all admissible $q',s,v$ of the nonexact tuples is at most
$V^{-2\eta}$. There is no factor for the number of possible
residues $s$. For the exact tuples we already had the
pointwise estimate \eqref{eq:exactcount}, uniform over
the permitted subsets.

Hence for every allowed $v$ in this dyadic range the sum of
squares of the masses of $\mu^{*j}$ modulo $v$ is at most
$V^{-\eta/2}$ for large $X$. Taking the square root bounds
the largest mass. Further convolution by a positive measure
of mass at most one cannot increase this maximum. Taking
$C_8$ sufficiently large in terms of the uniform bound on
$\log|Q|/L$ ensures $k_0\ge j$ whenever the range contributes.
Summing the exceptional estimates over $O(L)$ ranges proves
\eqref{eq:nc} with $\gamma=\eta/5$.
\end{proof}

\par\Needspace{7\baselineskip}\section{The multilinear sum and the final average}\label{sec:multilinear}

We finish the proof of Theorem~\ref{th:weyl}.
For a finite measure $\nu$ on a residue ring write
$\nu_v$ for its projection modulo a divisor $v$ of the modulus.

\subsect{From sets to weights}
We use the following form of Bourgain and Garaev
\cite[Lemma~1]{BG}. For any $\delta>0$ there exist
$r_*\ge1$, $\eps_*>0$ and $\tau_*>0$ such that for any
modulus $q'$ and sets $A_i\subset\Z/q'\Z$ satisfying
\begin{equation}\label{eq:bg}
    |A_i|>(q')^\delta,\qquad
    \max_{z\bmod v}|\{x\in A_i:x\equiv z\bmod v\}|
         < v^{-\delta}|A_i|
       \quad\big(v\mid q',\ v>(q')^{\eps_*}\big),
\end{equation}
one has, for $(u,q')=1$,
\begin{equation}\label{eq:bg2}
   \left|\sum_{x_i\in A_i}
       \e_{q'}(u x_1\cdots x_{r_*})\right|
                     \ll (q')^{-\tau_*}\prod_i |A_i|.
\end{equation}
Take $\delta=\gamma/8$ with $\gamma$ from
Proposition~\ref{prop:energy}. Decrease $\eps_*$ to at most
$1/2$ if necessary.

We claim a bound with a fixed power saving for complex
measures $\nu_i$ of total variation at most one satisfying
\[
           \|(|\nu_i|)_v\|_\infty\le v^{-\gamma/2}
                       \quad(v\mid q',\ v>(q')^{\eps_*}).
\]
Here $|\nu_i|$ denotes the measure of absolute masses.
Split the real and imaginary parts by sign and write each
nonnegative part as the integral for $0<t\le1$ of its
superlevel sets $A_t$. Fix $0<\lambda'<\gamma\eps_*/8$.
Levels with $t|A_t|<(q')^{-\lambda'}$ have integrated mass
at most
\[
       \int_0^1\min(q',(q')^{-\lambda'}/t)\dd t
                              \ll(q')^{-\lambda'}\log(2q').
\]
For all other levels we have $t\le(q')^{-\gamma/2}$ from
$v=q'$, hence $|A_t|\ge(q')^{\gamma/2-\lambda'}$.
In any class modulo a divisor as in \eqref{eq:bg}, the
number of points is at most
$(q')^{\lambda'}v^{-\gamma/2}|A_t|$. Thus \eqref{eq:bg}
holds for large $q'$. Apply \eqref{eq:bg2} on the good
levels and the trivial bound if any level is bad.
Since each integrated mass is at most one, the result is
\begin{equation}\label{eq:bgw}
       \left|\sum_{x_1,\ldots,x_{r_*}\bmod q'}
         \prod_i \nu_i(x_i)\,\e_{q'}(u x_1\cdots x_{r_*})
          \right| \ll(q')^{-\tau'}
\end{equation}
for some $\tau'>0$.

\subsect{Removing a second coordinate}
Simply fixing the vectors in \eqref{eq:vec} can destroy the
non-concentration of the inverses. We next show that the
number of possible vectors for a single variable can be a
fixed power of the modulus, with exponent independent of
$r_*,\eps_*$ and $\tau'$.

\begin{lem}\label{lem:side}
Let $\nu_i$ be complex measures on $(\Z/m\Z)\times Y_i$,
$1\le i\le r_*$, of total variation at most one, with
finite $Y_i$. Suppose
\begin{equation}\label{eq:marginal}
   \max_{z\bmod v}
     \sum_{x\equiv z\bmod v}\sum_{y\in Y_i}|\nu_i(x,y)|
         \le v^{-\gamma}
             \qquad(v\mid m,\ v\ge m^{\eps_*/2}).
\end{equation}
If $|Y_1|\le m^{\gamma/16}$ and $(u,m)=1$, then for some
$\tau''>0$ depending only on $\gamma$,
\begin{equation}\label{eq:side}
  \left|\sum_{\boldsymbol x,\boldsymbol y}
       \prod_i\nu_i(x_i,y_i)\,\e_m(u x_1\cdots x_{r_*})
             F(y_1,x_2,y_2,\ldots,x_{r_*},y_{r_*})\right|
                                  \ll_\gamma m^{-\tau''}
\end{equation}
for every $|F|\le1$ independent of $x_1$.
\end{lem}

\begin{proof}
Fix $y_1$ and start with $\rho(x)=\nu_1(x,y_1)$. While its
remaining variation exceeds $m^{-\gamma/8}$, choose a class
$t\bmod d$ maximizing
\begin{equation}\label{eq:greedy}
                   d^{\gamma/2}
                   \sum_{x\equiv t\bmod d}|\rho(x)|,\qquad d\mid m .
\end{equation}
The maximum exceeds $m^{-\gamma/8}$ by $d=1$.
For $d\ge\sqrt m$ it would be at most
$d^{-\gamma/2}\le m^{-\gamma/4}$ by \eqref{eq:marginal},
which still holds for the remaining measure. Thus
$m'=m/d>\sqrt m$.

Let $M$ be the absolute mass of this class. Remove it and
repeat, a finite procedure. On the piece just removed write
$x=t+d z$ and let $\lambda(z)=\rho(t+d z)/M$ for the
values of $\rho$ before removal. By maximality, comparison
with the subclass $t+d b\bmod d v$ gives
\[
           \sum_{z\equiv b\bmod v}|\lambda(z)|\le v^{-\gamma/2}
                                     \qquad(v\mid m').
\]
Apply Cauchy--Schwarz to the contribution of the normalized
piece over all other variables with their absolute weights.
This removes $F$ and the phase from $t$. The square is at
most
\[
     \sum_{z,z'\bmod m'}\lambda(z)\ov{\lambda(z')}
       \sum_{x_2,\ldots,x_{r_*}\bmod m}
        \e_{m'}\big(u(z-z')x_2\cdots x_{r_*}\big)
              \prod_{i=2}^{r_*}\sum_{y_i}|\nu_i(x_i,y_i)| ,
\]
where the bar denotes complex conjugation. The measure on
$z-z'$ has its absolute masses bounded by the convolution
of the absolute measure with its reflection, so the same
class bound holds. The other measures project to modulus
$m'$ with the required class bounds, since
$(m')^{\eps_*}\ge m^{\eps_*/2}$. Apply \eqref{eq:bgw} at
$m'$ and take the square root. This gives a fixed power
saving in $m$, without any coprimality assumption between
$d$ and $m'$.

The pieces over all $y_1$ have total absolute mass at most
one, so we may restore their masses and sum. The remainders
cost at most $|Y_1|m^{-\gamma/8}\le m^{-\gamma/16}$.
This proves \eqref{eq:side}.
\end{proof}

\subsect{Short progressions}
Take $b=\max(2,r_*)$ in Theorem~\ref{th:weyl}, and choose
$\theta_0$ to satisfy Proposition~\ref{prop:energy} and
$20(b+1)\theta_0<1$. These choices depend only on $D,n_*$.
Take $0<\eps<c_3\eps_*/6$ in the proposition, so it covers
all divisors in \eqref{eq:marginal} for $m=q'$ by
\eqref{eq:lastq}.

Suppose first that \eqref{eq:nc} holds for each of the
terminal progressions in \eqref{eq:iterated}. Fix the extra
variables beyond $r_*$, absorbing their inverses into the
unit frequency. Denote the normalizations of the remaining
variables by $N_i$. We use the additive group
\[
        G=(\Z/q'\Z)\times(\Z/c_{\rm r}\Z)^n,\qquad
                        x\longmapsto ((x-s)^{-1},V(x)).
\]
Write $\mu_i^+$ for the measure giving mass $1/N_i$ to
the image of each permitted input in progression $i$.
The projection on its first coordinate is exactly the
measure $\mu_i$ of Proposition~\ref{prop:energy}. Our
individual complex weights are dominated in absolute
mass by $\mu_i^+$ after normalization and collection of
equal images. The product of phases is a character of $G$
in any one variable with the others fixed, by
\eqref{eq:phasei} and \eqref{eq:vec}.

Let $k_i=\lceil C_8 L/\log N_i\rceil$. Use even powers to
preserve the product of weights. For a measure $\rho$ on
$G$ put $\wt\rho(y)=\ov{\rho(-y)}$, with the bar denoting
complex conjugation. At variable $i$ with current weight
$\rho_i$, raise the absolute sum to power $2k_i$ and apply
H\"older over the other variables with their absolute
weights, each of mass at most one. This bounds the power
by the corresponding sum with the inner sum raised in
absolute value to $2k_i$. Expansion gives the same phase
on $G$ with the $i$th weight replaced by
\[
        \rho_i^{*k_i}*\wt{\rho_i^{*k_i}},
        \qquad
        \left|\rho_i^{*k_i}*\wt{\rho_i^{*k_i}}\right|
                    \le (\mu_i^+)^{*k_i}*
                              \wt{(\mu_i^+)^{*k_i}} .
\]
This majorant has mass at most one. Its projection on the
first factor is $\mu_i^{*k_i}*\wt{\mu_i^{*k_i}}$ since
projection commutes with convolution. It satisfies
\eqref{eq:marginal} by \eqref{eq:nc}, since further
convolution cannot increase the largest projected mass.
Taking absolute values in later steps preserves the majorant.

After all $r_*$ steps the extra phase is a unit-bounded
function of the second coordinates alone. We have
\[
      c_{\rm r}^n\le X^{n\delta_*}\le(q')^{\gamma/16}
             \quad\text{since }q'\ge X^{1/(24n_*)}
\]
by \eqref{eq:constants} and \eqref{eq:lastq}. Thus we can
use Lemma~\ref{lem:side}. The total power paid is
$\prod_i(2k_i)\ll L^{r_*\theta}$ by \eqref{eq:short}.
Taking the corresponding root and restoring the extra
variables gives
\begin{equation}\label{eq:terminal}
                  S_{b+1}\ll\exp(-c_7 L^{1-r_*\theta}).
\end{equation}

\subsect{Averaging with the steps fixed}
We explain the order of summation in \eqref{eq:iterated}.
For fixed $\bu$, the bound holds uniformly over all regular
choices of the divisor $q$, the residue $s$, the initial
unit numerator and the weights. We may take the supremum
over such choices before the average over $\bu$, using
zero if none are available. For each fixed chain of
differences keep only the size constraints in the indexing
set of the sum, inserting the gcd conditions as indicators
inside. In particular for each variable its step is fixed
before averaging over $\bu$ and its class.

Now average over $\bu$ with normalization $\cB$.
For any one terminal variable, its class is marginally
uniform modulo its step. Thus Proposition~\ref{prop:energy}
bounds by $O(X^{-c_6})$ the joint mass in $\bu$ and the
classes for which the retained gcd conditions hold and
\eqref{eq:nc} fails for that variable for any permitted
data. The union over $b+1$ variables has the same bound up
to a constant. For all other retained terms use
\eqref{eq:terminal}, uniformly even for the supremum.
The total weight of the chains is $O_b(L^b)$. It follows
from \eqref{eq:iterated} and H\"older that
\[
        \cB^{-1}\sum_{\bu}\sup S_1\ll\exp(-c_8 T),
\]
since $1-r_*\theta>1-2(b+1)\theta$.
Multiplying by the original normalizations costs
$O(H\cB\prod_j P_j)=O(M\prod_j P_j)$, and the separated
choices cost $\exp(O(U))$. Since $U=o(T)$, the exceptional
box points of Lemma~\ref{lem:box} dominate the resulting
bound. This proves \eqref{eq:weyl} and completes the proof
of the theorem.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the mathematical investigation, proofs, drafting, literature
search and internal reviews. No part is claimed to have been
verified and understood by a human. The accompanying
Python program \texttt{firstroot\_checks.py} tests finite
cases of interpolation, phase decomposition and the
stopped expansion. The file \texttt{FirstRoot.lean} uses
Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It checks a finite-law comparison with the stopping rule of
Lemma~\ref{lem:stop} under explicit joint mass and test
hypotheses (\texttt{markedComparison}), the deterministic
class selection in \eqref{eq:greedy} (\texttt{selectClass})
and selected algebraic identities, including the cocycle
with a nonunit step (\texttt{dividedCycle}, \texttt{unitCycle}).
The Haar model, exponential sum estimates and asymptotic
conclusions are outside the scope of these checks.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}